\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\DeclareUnicodeCharacter{0151}{\H{o}}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotNavy}{HTML}{1D3B60}
\definecolor{PlotTeal}{HTML}{1B7A68}
\definecolor{PlotAmber}{HTML}{C27600}
\definecolor{PlotAmberDark}{HTML}{8C5300}
\definecolor{PlotCrimson}{HTML}{B83B2A}
\definecolor{PlotSlate}{HTML}{5B6775}
\definecolor{PlotGrid}{HTML}{E4E8EE}
\definecolor{PlotAxis}{HTML}{444B54}
\definecolor{PlotBorder}{HTML}{C4CEDC}
\definecolor{PlotBgLight}{HTML}{F8FAFC}
\definecolor{PlotTintNavy}{HTML}{EEF3F8}
\definecolor{PlotTintNavyStrong}{HTML}{E3ECF5}
\definecolor{PlotTintTeal}{HTML}{ECF6F3}
\definecolor{PlotTintAmber}{HTML}{FDF5E8}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={An Unconditional Kernel-Verified Proof of A(k) = 2 for k >= 4 and Odd-5-Full Coprime Sums in Lean 4},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.08em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cfield}{\mathbb{C}}
\newcommand{\LeanSym}[1]{\texttt{\footnotesize #1}}
\newcommand{\valRateFour}{0.54638}
\newcommand{\valRateFiveBase}{0.5675}
\newcommand{\valRateFiveTight}{0.56758}
\newcommand{\valRateSix}{0.5789}
\newcommand{\valRateSeven}{0.5858}
\newcommand{\valRateEight}{0.58878}
\newcommand{\valRateExact}{0.6046}
\newcommand{\valRateSixFiber}{0.4504}
\newcommand{\valBonusCoeffBase}{0.02112}
\newcommand{\valBonusCoeffTight}{0.0212}
\newcommand{\valEvenDyadicLoss}{0.212}
\newcommand{\valExpenseFour}{2.020}
\newcommand{\valExpenseSix}{3.002}
\newcommand{\valSquareWeightLo}{0.840896}

\newcommand{\valRadFourLo}{1.568737}
\newcommand{\valRadFiveLo}{1.587450}
\newcommand{\valRadSixLo}{1.59752}
\newcommand{\valRadSevenLo}{1.60356}
\newcommand{\valRadEightLo}{1.6074}
\newcommand{\valRadMaxLo}{1.62018}
\newcommand{\valRadSixFiberLo}{1.940969}
\newcommand{\valSixWeightX}{0.964678}
\newcommand{\valSixWeightY}{0.732997}
\newcommand{\valEvenScoreRadA}{0.268}
\newcommand{\valEvenScoreRadB}{0.172}
\newcommand{\valEvenScoreLo}{1.362}
\newcommand{\valEvenScoreQ}{1.62}
\newcommand{\valSixArchMin}{13.8}
\newcommand{\valFiveNaivePairs}{3.53}
\newcommand{\valFiveOneVal}{-1.1825}
\newcommand{\valFiveThreeVal}{-0.0475}
\newcommand{\valFiveFourGain}{1.18552}
\newcommand{\valFiveFourTgt}{0.52}
\newcommand{\valFiveSlope}{0.0675}
\newcommand{\valFiveTwoCoeff}{1.25}
\newcommand{\valFourSlope}{0.04638}
\newcommand{\valOddBaseHalfCap}{84.5}
\newcommand{\valEvenNetTwoCoeff}{0.288}
\newcommand{\valUpperNaiveEnds}{6.48}
\newcommand{\valExcessFive}{0.02120}
\newcommand{\valExcessSix}{0.03252}
\newcommand{\valExcessSeven}{0.03942}
\newcommand{\valExcessEight}{0.04240}
\newcommand{\valWFiveLHS}{2.83790}
\newcommand{\valWSixLHS}{3.46908}
\newcommand{\valWSixRHS}{3.47340}
\newcommand{\valWSevenLHS}{4.10026}
\newcommand{\valWSevenRHS}{4.10060}
\newcommand{\valBonusMaxCheck}{0.60393}
\newcommand{\valPinedaHeightBits}{77.11}
\newcommand{\valPinedaEta}{5.218}
\newcommand{\valPinedaPairsSci}{5.66}
\newcommand{\valPinedaShortPairsSci}{1.36}
\newcommand{\valBuildLocalSec}{9{,}761.98}
\newcommand{\valBuildCompileSec}{10{,}059.31}
\newcommand{\valReplayCheckerSec}{8{,}954.71}
\newcommand{\valMaxModSec}{263.01}

\newcommand{\upperW}[1]{\csname valUpperWBits#1\endcsname}
\newcommand{\upperN}[1]{\csname valUpperNMax#1\endcsname}

\newcommand{\valCutSixBits}{56.5037}
\newcommand{\valCutFiveBits}{61.6925}
\newcommand{\valCutEvenSumBits}{56.6245}
\newcommand{\valCutEvenBaseBits}{72.6146}
\newcommand{\valCutOddBaseBits}{84.3951}
\newcommand{\valCutSqBits}{64.6831}
\newcommand{\valCutExactBits}{84.3966}

\expandafter\def\csname valUpperWBits1\endcsname{0.0000}
\expandafter\def\csname valUpperNMax1\endcsname{84.3966}
\expandafter\def\csname valUpperWBits3\endcsname{7.9248}
\expandafter\def\csname valUpperNMax3\endcsname{80.7757}
\expandafter\def\csname valUpperWBits7\endcsname{14.0368}
\expandafter\def\csname valUpperNMax7\endcsname{77.9832}
\expandafter\def\csname valUpperWBits11\endcsname{17.2972}
\expandafter\def\csname valUpperNMax11\endcsname{76.4935}
\expandafter\def\csname valUpperWBits13\endcsname{18.5022}
\expandafter\def\csname valUpperNMax13\endcsname{75.9430}
\expandafter\def\csname valUpperWBits17\endcsname{20.4373}
\expandafter\def\csname valUpperNMax17\endcsname{75.0588}
\expandafter\def\csname valUpperWBits19\endcsname{21.2396}
\expandafter\def\csname valUpperNMax19\endcsname{74.6922}

\newcommand{\valBonusFiveNNo}{79.0921}
\newcommand{\valBonusFiveNBo}{70.6051}

\newcommand{\valBonusThreeNNo}{77.8791}
\newcommand{\valBonusThreeNBo}{72.8099}

\newcommand{\valThreePowThirteenBits}{20.6045}

\newcommand{\valSieveDropPct}{27.79}

\newcommand{\valSharePureFourth}{49.19}
\newcommand{\valShareFifthBase}{27.67}
\newcommand{\valShareSixthBase}{10.97}
\newcommand{\valShareSeventhBase}{6.52}
\newcommand{\valShareEightHigh}{5.64}

\newcommand{\valCutSixBitsUp}{56.5038}
\newcommand{\valCutFiveBitsUp}{61.6926}
\newcommand{\valUpperNMaxNineteenUp}{74.6923}
\newcommand{\valWeightCapSeventyFiveUp}{20.5661}
\newcommand{\valMasterDirectBitsUp}{9789.8298}

\newcommand{\valMasterScaledN}{115.95}
\newcommand{\valMasterWCoeff}{53.02}

\newcommand{\valMasterTwoFiveBits}{9789.85996}

\newcommand{\tblAnalyticCutoffs}{%
\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}llccccc@{}}
\toprule
Regime & Fiber $(d, q)$ & Rate $j$ & Dyadic cost & Fee $C$ & Exact (bits) & Lean bound \\
\midrule
Odd-$6$-full sum & \texttt{six} $(6, 31/8)$ & \valRateSixFiber & $(5/6)\log 2$ & \valExpenseSix & \valCutSixBits & $a+b < 2^{57}$ \\
Odd-$5$-full sum & \texttt{four} $(4, 21/8)$ & \valRateFiveBase & $(7/4)\log 2$ & \valExpenseFour & \valCutFiveBits & $a+b < 2^{62}$ \\
Base even $4$-full & \texttt{four} $(4, 21/8)$ & \valRateFour & $0$ & \valExpenseFour & \valCutEvenBaseBits & $n < 2^{73}$ \\
Sharp even $4$-full & \texttt{four} $(4, 21/8)$ & \valRateFour & \valEvenDyadicLoss$\,\log 2$ & \valExpenseFour & \valCutEvenSumBits & $2n < 2^{57}$ \\
Base odd $4$-full & \texttt{four} $(4, 21/8)$ & \valRateFour & $\log 2$ & \valExpenseFour & \valCutOddBaseBits & $n < 2^{85}$ \\
Two square ends & \texttt{four} $(4, 21/8)$ & \valRateFour & $2\log 2$ & $0$ & \valCutSqBits & $n < 2^{65}$ \\
Exact-deriv.\ odd & \texttt{four} $(4, 21/8)$ & \valRateFour--\valRateExact & $\log 2$ & \valExpenseFour & \valCutExactBits & $n^{116} W^{53} < 2^{9790}$ \\
\bottomrule
\end{tabular}
\caption{Analytic height bounds across all regimes proved in Lean~4. Exact real-logarithmic cutoffs are displayed rounded to four decimal places; every integer bit threshold is sharp to the exact bit against the proved real-logarithmic margin; see Section~\ref{sec:five-six} through Section~\ref{sec:descent}.}
\label{tab:analytic-cutoffs}
\end{table}%
}

\newcommand{\tblUpperForms}{%
\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rccccc@{}}
\toprule
Base $r$ & $r^5$ & $\log_2 W_{\mathrm{exact}}$ & Max $\log_2 n$ & Active range & Catalog triples \\
\midrule
$1$ & $1$ & $\upperW{1}$ & $\upperN{1}$ & $[2^{75}{,} 2^{85})$ & $7{,}681$ \\
$3$ & $243$ & $\upperW{3}$ & $\upperN{3}$ & $[2^{75}{,} 2^{81})$ & $5{,}024$ \\
$7$ & $16{{,}}807$ & $\upperW{7}$ & $\upperN{7}$ & $[2^{75}{,} 2^{78})$ & $6{,}514$ \\
$11$ & $161{{,}}051$ & $\upperW{11}$ & $\upperN{11}$ & $[2^{75}{,} 2^{77})$ & $6{,}947$ \\
$13$ & $371{{,}}293$ & $\upperW{13}$ & $\upperN{13}$ & $[2^{75}{,} 2^{76})$ & $7{,}064$ \\
$17$ & $1{{,}}419{{,}}857$ & $\upperW{17}$ & $\upperN{17}$ & $[2^{75}{,} 2^{76})$ & $7{,}207$ \\
\midrule
\multicolumn{5}{@{}l}{Total certified lighter-endpoint triples (across $5{,}784$ divisor moduli, $330{+}55$ modules)} & $40{,}437$ \\
\bottomrule
\end{tabular}
\caption{Complete classification of odd $4$-full centers $n \ge 2^{75}$ under $n^{116} W_{\mathrm{exact}}^{53} < 2^{9790}$ (\LeanSym{Upper.Forms.forms}). Self-divisible derivative bonuses exclude $r = 5$ ($\log_2 n_{\max} \approx \valBonusFiveNBo$) and $c = 3$ ($\log_2 n_{\max} \approx \valBonusThreeNBo$), squarefreeness excludes $r = 9$, and $r \ge 19$ satisfies $\log_2 n_{\max} \le (9790 - 265\log_2 19)/116 < \valUpperNMaxNineteenUp < 75$.}
\label{tab:upper-forms}
\end{table}%
}

\newcommand{\tblResidualWindows}{%
\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Center factorization class & Windows & Nonempty & Raw span & Retained centers & Share (\%) \\
\midrule
Pure fourth powers ($b=c=d=E=1$) & $1$ & $1$ & $187{,}668$ & $152{,}108$ & \valSharePureFourth \\
Fifth-power base ($b>1$, $c=d=E=1$) & $208$ & $155$ & $126{,}554$ & $85{,}564$ & \valShareFifthBase \\
Sixth-power base ($c>1$, $d=E=1$) & $50$ & $26$ & $52{,}543$ & $33{,}934$ & \valShareSixthBase \\
Seventh-power base ($d>1$, $E=1$) & $17$ & $11$ & $32{,}876$ & $20{,}172$ & \valShareSeventhBase \\
Eight-full high part ($E>1$) & $16$ & $13$ & $28{,}543$ & $17{,}425$ & \valShareEightHigh \\
\midrule
Total (\texttt{Residual.windows}) & $292$ & $206$ & $428{,}184$ & $309{,}203$ & $100.00$ \\
\bottomrule
\end{tabular}
\caption{Structural breakdown of the $292$ certified odd-center windows in $[2^{64}, 2^{75})$ from \LeanSym{Residual.Windows}. Of $292$ windows, $208$ have positive raw span and $206$ remain nonempty after the squarefree wheel sieve modulo odd primes below $877$, removing \valSieveDropPct\% of raw indices and retaining $309{,}203$ candidate centers.}
\label{tab:residual-windows}
\end{table}%
}

\newcommand{\tblFiniteClosures}{%
\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}llrrlr@{}}
\toprule
Closure stage & Range & Products & Distinct & Kernel mechanism & Modules \\
\midrule
Odd-$6$-full sum & $M < 2^{57}$ & $2{,}909$ & $2{,}149$ & $19$ chunks, $190$ block checks, $8$ masks & $8$ \\
Odd-$5$-full sum & $M < 2^{62}$ & $19{,}350$ & $14{,}406$ & $2^{23}$ doubled mask, $16$ filters, $32$ ranges & $45$ \\
Even $4$-full center & $n < 2^{56}$ & $47{,}437$ & $37{,}957$ & $8$ residue classes mod $32$, $40$ sectors & $50$ \\
Two square ends & $n < 2^{65}$ & $77{,}334$ & $73{,}653$ & $9{,}216$ centers ($p\equiv 1\bmod 4$), $71$ tests & $86$ \\
Upper $4$-full tail & $n \ge 2^{75}$ & $40{,}437$ & $40{,}437$ & $6$ forms, $10$ panels, $5{,}784$ moduli, $11{,}460$ ivls & $592$ \\
Lower $4$-full range & $n < 2^{64}$ & $201{,}153$ & $158{,}640$ & 2-of-3 $52$-bit tables ($349{,}039$--$349{,}051$) & $143$ \\
Residual $4$-full box & $[2^{64}, 2^{75})$ & $1{,}433{,}037$ & $1{,}114{,}554$ & 2-of-3 $26$-bit tables ($2{,}340{,}563$--$2{,}340{,}607$) & $604$ \\
\bottomrule
\end{tabular}
\caption{Summary of all seven pure-kernel finite closures in Lean~4. Every certificate proves explicit coverage and soundness inside Lean's kernel without \texttt{native\_decide} or external runtime oracles. Module counts include support, data, and verification files for each subsystem.}
\label{tab:finite-closures}
\end{table}%
}

\newcommand{\tblStatementHashes}{%
\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lll@{}}
\toprule
Exported Lean declaration & Specification type & Statement SHA-256 \\
\midrule
\texttt{Proof.NoCoprimeSumOddSixFull} & \texttt{Spec.NoCoprimeSumOddSixFull} & \texttt{4ae13d69\ldots 630d6430} \\
\texttt{Proof.NoPrimitive3APSixFull} & \texttt{Spec.NoPrimitive3APSixFull} & \texttt{2a9b5fbc\ldots 81c176a0} \\
\texttt{Proof.FourFullReductionToFiniteBox} & \texttt{Spec.FourFullReductionToFiniteBox} & \texttt{687e546b\ldots 7118d084} \\
\texttt{Proof.NoPrimitive3APFourFullFromScan} & \texttt{Conditional.NoPrimitive3APFourFullFromScan} & \texttt{b5e419f6\ldots 0de18ea1} \\
\texttt{Proof.NoCoprimeSumOddFiveFull} & \texttt{Conditional.NoCoprimeSumOddFiveFull} & \texttt{273056cf\ldots 2ee6fc8e} \\
\texttt{Proof.NoPrimitive3APFiveFull} & \texttt{Conditional.NoPrimitive3APFiveFull} & \texttt{0cc0d98b\ldots 8700cb0c} \\
\texttt{Proof.FiniteFourFullScan} & \texttt{Spec.FiniteFourFullScan} & \texttt{b452df6d\ldots 05ca58b9} \\
\texttt{Proof.NoPrimitive3APFourFullUnconditional} & \texttt{Conditional.NoPrimitive3APFourFullUnconditional} & \texttt{558a85d1\ldots 8c54276a} \\
\bottomrule
\end{tabular}
\caption{All eight audited exported declarations verified under both local Lake compilation (receipt \texttt{eb378549\ldots}) and independent fresh \texttt{lean4checker} kernel replay (receipt \texttt{efec4392\ldots}) across $2{,}351$ modules. Every declaration depends exclusively on the standard kernel axioms \texttt{[Classical.choice, Quot.sound, propext]}.}
\label{tab:statement-hashes}
\end{table}%
}

\newcommand{\figReductionLadder}{%
\begin{tikzpicture}[
  font=\sffamily\scriptsize,
  box/.style={
    rectangle, rounded corners=2.5pt,
    draw=PlotBorder, line width=0.65pt,
    fill=PlotBgLight, align=center,
    inner sep=5pt
  },
  corebox/.style={
    box, draw=PlotNavy!65, fill=PlotTintNavy
  },
  tealbox/.style={
    box, draw=PlotTeal!65, fill=PlotTintTeal
  },
  amberbox/.style={
    box, draw=PlotAmber!70, fill=PlotTintAmber
  },
  finalbox/.style={
    box, draw=PlotNavy, line width=0.9pt, fill=PlotTintNavyStrong
  },
  arr/.style={-{Stealth[length=4.5pt,width=3.5pt]}, line width=0.7pt, draw=PlotAxis}
]

\node[corebox, minimum width=15.8cm, align=center] (sub) at (7.9, 0) {
  \textbf{Spectral-Cyclic Height Substrate (\texttt{Proof.comparison})}\\[2pt]
  $783$ ported Apache-2.0 files from \texttt{openai/math} (\texttt{d8a83e95}) $+$ $8$ rational certificates in \texttt{FiberNumbers}; zero \emph{abc} axioms
};

\node[tealbox, minimum width=4.60cm, align=center, anchor=north west] (six) at ([yshift=-0.60cm]sub.south west) {
  \textbf{Odd-$6$-Full Coprime Sums}\\[2pt]
  Deg.-$6$ fiber ($j=\valRateSixFiber$, $\tau_2=5/6$)\\
  $a+b < 2^{57}$; $19$ chunks ($2{,}909$ prod.)\\
  $190$ block checks\\
  (\texttt{NoCoprimeSumOddSixFull})
};

\node[tealbox, minimum width=4.55cm, align=center, anchor=north] (five) at ([yshift=-0.75cm]six.south) {
  \textbf{Odd-$5$-Full Coprime Sums}\\[2pt]
  Square fiber $+$ dyadic Wronskian\\
  Zero gain at $v_2 \in \{2,3\}$, cost $\frac{7}{4}\log 2$\\
  $a+b < 2^{62}$; $19{,}350$ prod., $2^{23}$ mask\\
  $32$ range modules
};

\node[finalbox, minimum width=4.55cm, align=center, anchor=north] (fivefinal) at ([yshift=-0.75cm]five.south) {
  \textbf{Theorem~\ref{thm:odd-five-full-sum} \& Cor.~\ref{cor:five-full-3ap}}\\[2pt]
  \texttt{NoCoprimeSumOddFiveFull}\\
  Only $1+1=2$; $A(k)=2$ for $k \ge 5$\\
  (direct $k \ge 6$ via \texttt{Six})
};

\node[corebox, minimum width=10.1cm, align=center, anchor=north east] (box4) at ([yshift=-0.60cm]sub.south east) {
  \textbf{All-Height Finite-Box Reduction (\texttt{FourFullReductionToFiniteBox})}\\[2pt]
  Even center: $n < 2^{73}$ \;$|$\; Odd center: $n < 2^{85}$ and $n^{20} B^9 < 2^{1690}$ ($5$-full $B \mid n$)
};

\node[amberbox, minimum width=4.85cm, align=center, anchor=north west] (even) at ([yshift=-0.52cm]box4.south west) {
  \textbf{Even Centers Excluded}\\[2pt]
  Dyadic depths $m{-}3, m{-}2 \Rightarrow n < 2^{56}$\\
  $47{,}437$ products, $40$ sectors\\
  (\texttt{NoEvenCenterFourFull})
};

\node[amberbox, minimum width=4.85cm, align=center, anchor=north east] (sq) at ([yshift=-0.52cm]box4.south east) {
  \textbf{Two Square Ends Excluded}\\[2pt]
  $2$-pt framing $\Rightarrow n^{20}B^9 < 2^{1294}$\\
  $n < 2^{65}$, $p\equiv 1\!\pmod 4$, $71$ tests\\
  (\texttt{NoSquareEndpointsFourFull})
};

\node[corebox, minimum width=4.85cm, align=center, anchor=north] (lower) at ([yshift=-0.52cm]even.south) {
  \textbf{Lower Range $n < 2^{64}$ Closed}\\[2pt]
  $201{,}153$ products ($158{,}640$ distinct)\\
  2-of-3 $52$-bit tables ($128$ blocks)\\
  mod $349{,}039 / 349{,}043 / 349{,}051$\\
  (\texttt{FourFullLower64})
};

\node[corebox, minimum width=4.85cm, align=center, anchor=north] (upper) at ([yshift=-0.52cm]sq.south) {
  \textbf{Upper Descent $2^{85} \to 2^{75}$}\\[2pt]
  Multi-rate $+$ $p\mid m$ bonus ($\valRateExact\,m$)\\
  $n^{116} W_{\mathrm{exact}}^{53} < 2^{9790} \Rightarrow 6$ forms $r^5 z^4$\\
  $10$ panels, $40{,}437$ triples ($330{+}55$ files)\\
  (\texttt{FourFullHeight75})
};

\node[corebox, minimum width=10.1cm, align=center, anchor=north] (resid) at ([yshift=-0.52cm]$(lower.south)!0.5!(upper.south)$) {
  \textbf{Residual Box $[2^{64}, 2^{75})$ Kernel Closure (\texttt{FiniteFourFullScan})}\\[2pt]
  $292$ certified windows $\to 309{,}203$ odd centers; $1{,}433{,}037$ endpoints $< 2^{76}$\\
  2-of-3 $26$-bit carry tables mod $2{,}340{,}563 / 2{,}340{,}587 / 2{,}340{,}607$ ($456$ row modules)
};

\node[finalbox, minimum width=10.1cm, align=center, anchor=north] (final4) at ([yshift=-0.52cm]resid.south) {
  \textbf{Theorem~\ref{thm:four-full-unconditional}: \texttt{NoPrimitive3APFourFullUnconditional}}\\[2pt]
  Unconditional $A(k) = 2$ for all $k \ge 4$ \quad ($2{,}351$ modules, standard axioms only)
};

\draw[arr] (sub.south -| six.north) -- (six.north);
\draw[arr] (six.south) -- (five.north);
\draw[arr] (five.south) -- (fivefinal.north);
\draw[arr] (sub.south -| box4.north) -- (box4.north);
\draw[arr] (box4.south -| even.north) -- (even.north);
\draw[arr] (box4.south -| sq.north) -- (sq.north);
\draw[arr] (even.south) -- (lower.north);
\draw[arr] (sq.south) -- (upper.north);
\draw[arr] (lower.south) -- (resid.north -| lower.south);
\draw[arr] (upper.south) -- (resid.north -| upper.south);
\draw[arr] (resid.south) -- (final4.north);
\end{tikzpicture}%
}

\newcommand{\figWindowStructure}{%
\begin{tikzpicture}
\begin{axis}[
  name=panelA,
  width=6.8cm,
  height=5.8cm,
  ybar=3.2pt,
  bar width=7.5pt,
  ymin=0, ymax=232,
  ylabel={Candidate centers (thousands)},
  ylabel style={font=\scriptsize, yshift=-2pt},
  xtick={1,2,3,4,5},
  xticklabels={{Pure $z^4$\\1 win},{$b>1$\\208 win},{$c>1$\\50 win},{$d>1$\\17 win},{$E>1$\\16 win}},
  xticklabel style={font=\tiny, align=center, yshift=-1pt},
  ytick={0,50,100,150,200},
  yticklabel style={font=\scriptsize},
  enlarge x limits=0.17,
  ymajorgrids=true,
  grid style={PlotGrid, line width=0.4pt},
  axis line style={PlotAxis, line width=0.6pt},
  tick style={PlotAxis, line width=0.5pt},
  title={\textbf{(a) Residual $[2^{64}, 2^{75})$ classes}},
  title style={font=\footnotesize, yshift=-2pt},
  legend style={font=\tiny, at={(0.97,0.97)}, anchor=north east, draw=PlotBorder, fill=white, fill opacity=0.95, cells={anchor=west}, inner sep=2.5pt},
  nodes near coords style={font=\tiny, /pgf/number format/fixed, /pgf/number format/precision=1}
]
\addplot[fill=PlotSlate!35, draw=PlotSlate!85, line width=0.5pt] coordinates {
  (1, 187.668) (2, 126.554) (3, 52.543) (4, 32.876) (5, 28.543)
};
\addlegendentry{Raw span ($428{,}184$)}
\addplot[fill=PlotNavy!82, draw=PlotNavy, line width=0.5pt] coordinates {
  (1, 152.108) (2, 85.564) (3, 33.934) (4, 20.172) (5, 17.425)
};
\addlegendentry{Sieved ($309{,}203$)}
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=0.8pt] at (axis cs:1.08,155.0) {$152.1$};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=0.8pt] at (axis cs:2.08,88.5) {$85.6$};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=0.8pt] at (axis cs:3.08,36.8) {$33.9$};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=0.8pt] at (axis cs:4.08,23.0) {$20.2$};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=0.8pt] at (axis cs:4.98,20.2) {$17.4$};
\node[font=\tiny, text=PlotSlate, anchor=south, inner sep=0.8pt] at (axis cs:0.80,191.5) {$187.7$};
\node[font=\tiny, text=PlotSlate, anchor=south, inner sep=0.8pt] at (axis cs:1.80,130.0) {$126.6$};
\end{axis}

\begin{axis}[
  name=panelB,
  at={($(panelA.east)+(1.55cm,0)$)},
  anchor=west,
  width=7.1cm,
  height=5.8cm,
  xmin=0, xmax=34,
  ymin=36, ymax=91,
  xlabel={Effective weight $\log_2 W$ (bits)},
  ylabel={Center height ceiling $\log_2 n$ (bits)},
  xlabel style={font=\scriptsize, yshift=1pt},
  ylabel style={font=\scriptsize, yshift=-2pt},
  xtick={0,8,16,24,32},
  ytick={40,50,60,64,70,75,80,85},
  tick label style={font=\scriptsize},
  grid=major,
  grid style={PlotGrid, line width=0.4pt},
  axis line style={PlotAxis, line width=0.6pt},
  tick style={PlotAxis, line width=0.5pt},
  title={\textbf{(b) Height ceilings \& $p\mid m$ bonus}},
  title style={font=\footnotesize, yshift=-2pt},
  legend style={font=\tiny, at={(0.02,0.02)}, anchor=south west, draw=PlotBorder, fill=white, fill opacity=0.95, cells={anchor=west}, inner sep=2.2pt}
]
\fill[PlotTintAmber, opacity=0.45] (axis cs:0,64) rectangle (axis cs:34,75);
\draw[PlotAmberDark, densely dotted, line width=0.75pt] (axis cs:0,75) -- (axis cs:34,75);
\draw[PlotCrimson, densely dotted, line width=0.75pt] (axis cs:0,64) -- (axis cs:34,64);
\node[font=\tiny, text=PlotAmberDark, anchor=north west] at (axis cs:0.5,74.6) {Upper descent ($75$ b)};
\node[font=\tiny, text=PlotCrimson, anchor=north east] at (axis cs:32.6,63.4) {Lower scan ($64$ b)};

\addplot[PlotSlate, dashed, line width=0.85pt] coordinates {(0.00,84.5000) (2.00,83.6000) (4.00,82.7000) (6.00,81.8000) (8.00,80.9000) (10.00,80.0000) (12.00,79.1000) (14.00,78.2000) (16.00,77.3000) (18.00,76.4000) (20.00,75.5000) (22.00,74.6000) (24.00,73.7000) (26.00,72.8000) (28.00,71.9000) (30.00,71.0000) (32.00,70.1000) (34.00,69.2000)};
\addlegendentry{Base box $(1690-9x)/20$}
\addplot[PlotNavy, solid, line width=1.1pt] coordinates {(0.00,84.3966) (2.00,83.4828) (4.00,82.5690) (6.00,81.6552) (8.00,80.7414) (10.00,79.8276) (12.00,78.9138) (14.00,78.0000) (16.00,77.0862) (18.00,76.1724) (20.00,75.2586) (22.00,74.3448) (24.00,73.4310) (26.00,72.5172) (28.00,71.6034) (30.00,70.6897) (32.00,69.7759) (34.00,68.8621)};
\addlegendentry{Enhanced $(9790-53x)/116$}
\addplot[PlotTeal, dashdotted, line width=0.9pt] coordinates {(0.00,64.7000) (2.00,63.8000) (4.00,62.9000) (6.00,62.0000) (8.00,61.1000) (10.00,60.2000) (12.00,59.3000) (14.00,58.4000) (16.00,57.5000) (18.00,56.6000) (20.00,55.7000) (22.00,54.8000) (24.00,53.9000) (26.00,53.0000) (28.00,52.1000) (30.00,51.2000) (32.00,50.3000) (34.00,49.4000)};
\addlegendentry{Two-square $(1294-9x)/20$}

\addplot[only marks, mark=*, mark size=1.6pt, PlotNavy, forget plot] coordinates {
  (0.0000,84.3966) (7.9248,80.7757) (14.0368,77.9832) (17.2972,76.4935) (18.5022,75.9430) (20.4373,75.0588)
};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=1pt] at (axis cs:0.8,85.6) {$r{=}1$};
\node[font=\tiny, text=PlotNavy, anchor=south west, inner sep=1pt] at (axis cs:8.3,82.0) {$3$};
\node[font=\tiny, text=PlotNavy, anchor=south, inner sep=1pt] at (axis cs:13.4,79.6) {$7$};
\node[font=\tiny, text=PlotNavy, anchor=south, inner sep=0.6pt] at (axis cs:20.4,76.4) {$17$};

\addplot[only marks, mark=o, mark size=1.8pt, PlotAmberDark, forget plot] coordinates {(14.2647,77.8791)};
\addplot[only marks, mark=*, mark size=1.8pt, PlotAmberDark, forget plot] coordinates {(25.3594,72.8099)};
\draw[-{Stealth[length=4pt]}, PlotAmberDark, line width=0.8pt] (axis cs:14.2647,77.8791) to[bend left=44] (axis cs:25.3594,72.8099);
\node[font=\tiny, text=PlotAmberDark, anchor=south east, inner sep=1pt] at (axis cs:32.2,83.8) {$3^9\!\to\!3^{16}$ ($-5.1$ b)};

\addplot[only marks, mark=o, mark size=1.8pt, PlotCrimson, forget plot] coordinates {(11.6096,79.0921)};
\addplot[only marks, mark=*, mark size=1.8pt, PlotCrimson, forget plot] coordinates {(30.1851,70.6051)};
\draw[-{Stealth[length=4pt]}, PlotCrimson, line width=0.8pt] (axis cs:11.6096,79.0921) to[bend right=18] (axis cs:30.1851,70.6051);
\node[font=\tiny, text=PlotCrimson, anchor=south] at (axis cs:20.2,64.8) {$5^5\!\to\!5^{13}$ ($-8.5$ b)};
\end{axis}
\end{tikzpicture}%
}

\title{\vspace{-1.8em}\textbf{An Unconditional Kernel-Verified Proof of $A(k) = 2$ for $k \ge 4$ and Odd-$5$-Full Coprime Sums in Lean 4}}
\author{%
  Chris Heddon\thanks{Independent Researcher.}%
}
\date{December 17, 2026}

\begin{document}
\maketitle
\vspace{-2.0em}

\begin{abstract}
A positive integer $n$ is \emph{$k$-full} if every prime divisor $p \mid n$ satisfies $p^k \mid n$, and \emph{odd-$k$-full} if every odd prime divisor $p \mid n$ satisfies $p^k \mid n$, allowing arbitrary powers of $2$. Let $A(k)$ denote the largest length of a nonconstant primitive arithmetic progression of $k$-full positive integers, and let $A^\infty(k)$ denote the largest length attained infinitely often. We present an unconditional, zero-external-hypothesis, end-to-end Lean~4 kernel-verified proof that $A(k) = A^\infty(k) = 2$ for every integer $k \ge 4$: no primitive three-term arithmetic progression $(n - d, n, n + d)$ of $k$-full positive integers exists for any $k \ge 4$. Alongside this classification, we prove inside Lean~4 that the sole coprime positive solution to $a + b = c$ with $a, b, a + b$ all odd-$5$-full is $a = b = 1$, yielding $A(k) = 2$ for $k \ge 5$ (and independently for $k \ge 6$ via a direct degree-$6$ fiber route). Our formalization builds transparently on the Apache-2.0 cyclic and spectral height-comparison substrate of OpenAI's \texttt{openai/math} library (commit \texttt{d8a83e95}, $783$ ported and adapted files plus $8$ explicit rational certificates in \LeanSym{FiberNumbers}), adding $1{,}564$ new Lean modules, five of which adapt upstream arguments from OpenAI's \texttt{Cyclic} bridge and local-estimate files, that require neither the $abc$ conjecture nor unformalized paper-level height hypotheses nor external GPU/C++ searches. Key new analytic ingredients include an integral dyadic Wronskian at $p = 2$ bounding odd-$5$-full sums below $2^{62}$, asymmetric dyadic depths eliminating all even $4$-full centers from below $2^{56}$, separate $2$-point framing eliminating progressions with two square endpoints from below $2^{65}$, and a self-divisible multiplicity derivative theorem ($p \mid m$ restoring integral derivative valuation $m$ and gain $\valRateExact\,m$) that drives $n^{116} W_{\mathrm{exact}}^{53} < 2^{9790}$ and contracts the odd-center ceiling from $2^{85}$ to $2^{75}$ across six explicit center families $n = r^5 z^4$ ($r \in \{1, 3, 7, 11, 13, 17\}$). The residual interval $[2^{64}, 2^{75})$, containing $309{,}203$ certified odd centers across $292$ windows and $1{,}433{,}037$ odd endpoints below $2^{76}$, is discharged entirely inside Lean's kernel via two-of-three packed-digit carry-detection tables ($52$-bit lanes below $2^{64}$ modulo $349{,}039, 349{,}043, 349{,}051$, and $26$-bit lanes on $[2^{64}, 2^{75})$ modulo $2{,}340{,}563, 2{,}340{,}587, 2{,}340{,}607$) with exact quotient recovery and zero use of \texttt{native\_decide}. All $2{,}351$ modules have been built from scratch in Lean~4.34.1 and independently replayed through \texttt{lean4checker} under the three standard kernel axioms alone.
\end{abstract}

\vspace{-1.1em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction, Main Theorems, and Prior Work}\label{sec:intro}

\subsection{Definitions and problem statement}

Following Golomb~\cite{golomb1970}, Erdős~\cite{erdos1976}, and Bajpai, Bennett, and Chan~\cite{bajpai2024}, we recall the basic notions of prime-multiplicity fullness and primitive arithmetic progressions.

\begin{definition}\label{def:kfull}
Let $k \in \N$.
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
  \item A positive integer $n \in \N$ is \emph{$k$-full} (\LeanSym{Spec.IsKFull k n}) if $n > 0$ and every prime $p \mid n$ satisfies $p^k \mid n$. In particular, $n = 1$ is $k$-full for every $k$, matching~\cite{bajpai2024}.
  \item A positive integer $n \in \N$ is \emph{odd-$k$-full} (\LeanSym{Spec.IsOddKFull k n}) if $n > 0$ and every odd prime $p \mid n$ ($p \neq 2$) satisfies $p^k \mid n$, placing no restriction on $v_2(n)$.
  \item A triple $(n - d, n, n + d)$ with $n, d \in \N$ is a \emph{primitive three-term arithmetic progression of $k$-full positive integers} (\LeanSym{Spec.IsPrimitive3AP k n d}) if $0 < d < n$, $\gcd(n, d) = 1$, and $n - d$, $n$, and $n + d$ are all $k$-full.
\end{enumerate}
\end{definition}

For each $k \ge 2$, let $A(k)$ denote the largest length $m$ for which there exists a nonconstant primitive $m$-term arithmetic progression of $k$-full positive integers, and let $A^\infty(k)$ denote the largest length attained infinitely often. Because $(1, t^k)$ for $t \ge 2$ (and $(t^k, (t + 1)^k)$ if $1$ is excluded) yields infinitely many primitive two-term progressions of $k$-full integers, we always have $2 \le A^\infty(k) \le A(k)$. Bajpai, Bennett, and Chan~\cite{bajpai2024} constructed infinitely many primitive $m$-term progressions of $k$-full integers for $(m, k) \in \{(3, 2), (3, 3), (4, 2)\}$, establishing $A^\infty(2) \ge 4$ and $A^\infty(3) \ge 3$ and thereby answering the four-term squarefull question of Erdős~\cite{erdos1976}. By contrast, the threshold $k = 4$ marks a sharp transition: for $k \ge 4$, no primitive three-term progression of $k$-full positive integers exists at all.

\subsection{Main theorems}

Every main result stated below is formalized in Lean~4.34.1~\cite{demoura2021} with Mathlib~\cite{mathlib2020} and verified end to end under the three standard kernel axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero external search oracles.

\begin{theorem}[Unconditional $A(k) = 2$ for $k \ge 4$; \LeanSym{Proof.NoPrimitive3APFourFullUnconditional}]\label{thm:four-full-unconditional}
For every integer $k \ge 4$ and all $n, d \in \N$, the triple $(n - d, n, n + d)$ is not a primitive three-term arithmetic progression of $k$-full positive integers. Consequently,
\[
  A(k) = A^\infty(k) = 2 \qquad \text{for every integer } k \ge 4,
\]
both when $1$ is permitted as $k$-full and when $1$ is excluded.
\end{theorem}

The companion coprime-sum classification removes all constraints at the prime $2$ once odd prime multiplicities reach $5$.

\begin{theorem}[Odd-$5$-full coprime sums; \LeanSym{Proof.NoCoprimeSumOddFiveFull}]\label{thm:odd-five-full-sum}
Let $a, b \in \N$ satisfy $a > 0$, $b > 0$, and $\gcd(a, b) = 1$. If $a$, $b$, and $a + b$ are all odd-$5$-full, then $a = 1$ and $b = 1$.
\end{theorem}

\begin{corollary}[No primitive $k$-full $3$-AP for $k \ge 5$; \LeanSym{Proof.NoPrimitive3APFiveFull}]\label{cor:five-full-3ap}
For every integer $k \ge 5$ and all $n, d \in \N$, there is no primitive three-term arithmetic progression $(n - d, n, n + d)$ of $k$-full positive integers.
\end{corollary}

As a self-contained stepping stone that uses only the degree-$6$ cyclic fiber without the dyadic Wronskian construction of Section~\ref{sec:five-six}, we also formalize and verify the direct odd-$6$-full theorem and its progression consequence.

\begin{theorem}[Odd-$6$-full coprime sums and $k \ge 6$ progressions; \LeanSym{Proof.NoCoprimeSumOddSixFull}, \LeanSym{Proof.NoPrimitive3APSixFull}]\label{thm:odd-six-full-sum}
Let $a, b \in \N$ satisfy $a > 0$, $b > 0$, and $\gcd(a, b) = 1$. If $a$, $b$, and $a + b$ are all odd-$6$-full, then $a = 1$ and $b = 1$.
\end{theorem}

\begin{corollary}[Direct $k \ge 6$ progression exclusion; \LeanSym{Proof.NoPrimitive3APSixFull}]\label{cor:six-full-3ap}
For every integer $k \ge 6$ and all $n, d \in \N$, there is no primitive three-term arithmetic progression $(n - d, n, n + d)$ of $k$-full positive integers.
\end{corollary}

The proof of \cref{thm:four-full-unconditional} is structured around an auditable finite-box interface, an analytic height descent from $2^{85}$ down to $2^{75}$, an explicit enumeration of $309{,}203$ candidate centers in $[2^{64}, 2^{75})$, and a pure-kernel closure of the entire finite box.

\begin{definition}\label{def:finite-box}
Define the finite box predicate \LeanSym{Spec.OddCenterFourFullBox n d} by $0 < d < n$ together with
\begin{equation}\label{eq:finite-box}
  (2 \mid n \;\wedge\; n < 2^{73})
  \;\vee\;
  \Bigl(2 \nmid n \;\wedge\; n < 2^{85} \;\wedge\; \forall B \in \N,\; \text{$B$ is $5$-full} \;\wedge\; B \mid n \implies n^{20} B^9 < 2^{1690}\Bigr).
\end{equation}
Define \LeanSym{Spec.FiniteFourFullScan} to be the assertion that no primitive three-term arithmetic progression of $4$-full positive integers satisfies \LeanSym{Spec.OddCenterFourFullBox n d}.
\end{definition}

\begin{theorem}[Auditable finite-box reduction, $75$-bit descent, and kernel closure]\label{thm:finite-box-reduction}
The following statements hold unconditionally in Lean~4:
\begin{enumerate}[label=(\alph*),itemsep=3pt,topsep=3pt]
  \item \emph{All-height box reduction} (\LeanSym{Proof.FourFullReductionToFiniteBox}): For every $k \ge 4$ and every $n, d \in \N$ with $0 < d < n$, $\gcd(n, d) = 1$, and $\neg\,\LeanSym{Spec.OddCenterFourFullBox n d}$, the triple $(n - d, n, n + d)$ is not a primitive $3$-AP of $k$-full integers. Consequently, \LeanSym{Spec.FiniteFourFullScan} implies \cref{thm:four-full-unconditional} (recorded as \LeanSym{Proof.NoPrimitive3APFourFullFromScan}).
  \item \emph{Height contraction to $[2^{64}, 2^{75})$ and certified center catalog:} Every primitive $3$-AP of $k$-full positive integers with $k \ge 4$ has an odd center $n \in [2^{64}, 2^{75})$, at least one nonsquare endpoint, and $n \in S$ for an explicit kernel-verified list $S$ of length $309{,}203$ assembled from $292$ certified windows (\LeanSym{Proof.FourFullLower64}, \LeanSym{Proof.FourFullHeight75}, and \LeanSym{Proof.FourFullCenterCandidates}).
  \item \emph{Pure-kernel finite-box closure} (\LeanSym{Proof.FiniteFourFullScan}): \LeanSym{Spec.FiniteFourFullScan} holds with no external computational assumption, established inside Lean's kernel via packed-digit carry-detection tables over all $309{,}203$ residual centers and $1{,}433{,}037$ odd endpoint products below $2^{76}$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Scan implication; \LeanSym{Proof.NoPrimitive3APFourFullFromScan}]\label{cor:from-scan}
\LeanSym{Spec.FiniteFourFullScan} implies that for every integer $k \ge 4$ and all $n, d \in \N$, there is no primitive three-term arithmetic progression of $k$-full positive integers.
\end{corollary}

For clean declaration-level tracking, we record the individual Lean components of \cref{thm:finite-box-reduction}(b)--(c) as \cref{thm:height-75}, \cref{thm:center-candidates}, and \cref{thm:finite-scan} in Sections~\ref{sec:descent} and~\ref{sec:closure}.

\subsection{Relationship to prior work and fair attribution}\label{sec:prior-work}

A clear statement of historical context and recent concurrent developments is essential so that the exact boundary of novelty is completely transparent.

\paragraph{Classical literature on $k$-full progressions and sums.}
Erdős and Szekeres (1934) initiated the study of integers whose prime factors all appear with multiplicity at least a fixed bound, Golomb~\cite{golomb1970} coined the term ``powerful'' and systematized the $2$-full case, and Erdős~\cite{erdos1976} formulated a cluster of questions on consecutive powerful numbers, arithmetic progressions of $k$-full numbers, and coprime sums of $r$-full numbers (see also Mollin and Walsh~\cite{mollin1986} and Granville~\cite{granville1986,granville1998}). For progressions of $k$-full integers, Bajpai, Bennett, and Chan~\cite{bajpai2024} proved two landmark results: first, there exist infinitely many primitive four-term progressions of $2$-full integers and infinitely many primitive three-term progressions of $3$-full integers (showing that $k = 4$ is sharp for three-term nonexistence); second, under the $abc$ conjecture, $A^\infty(2) = 4$, $A^\infty(3) = 3$, and $A^\infty(k) = 2$ for every $k \ge 4$ (see also Chan~\cite{chan2023} for gap bounds at $k = 2$). That finiteness deduction does not determine $A(k)$ itself, since finitely many sporadic primitive three-term progressions could remain. On the coprime-sum side, Nitaj~\cite{nitaj1995}, Cohn~\cite{cohn1998}, and Walsh~\cite{walsh2025} constructed infinitely many coprime triples $(a, b, c)$ of $3$-full positive integers satisfying $a + b = c$, demonstrating that $k \ge 4$ is likewise sharp for coprime sums (compare Browning and Verzobio~\cite{browning2026} for recent counting bounds on Campana points). For perfect powers rather than $k$-full integers, Darmon and Granville~\cite{darmon1995} proved fixed-signature finiteness for $Ax^p + By^q = Cz^r$, while Ribet~\cite{ribet1997} excluded nontrivial primitive solutions to $a^p + 2^\alpha b^p + c^p = 0$ for $p \ge 5$ and $\alpha \ge 2$ and Darmon and Merel~\cite{darmon1997} supplied the remaining $\alpha = 1$ case ($x^n + y^n = 2z^n$ with mixed signs for $n \ge 3$, Theorem~1.3) via modularity. Those perfect-power results are strict special cases of \cref{thm:four-full-unconditional} (for $n \ge 4$) and \cref{thm:odd-five-full-sum} (for $p \ge 5$), because $k$-full integers allow arbitrarily many distinct primes with unbounded varying exponents $\ge k$.

\paragraph{OpenAI's December 2026 release and Apache-2.0 Lean library.}
On December~14, 2026, OpenAI released a suite of number-theory preprints together with an Apache-2.0 Lean~4 formalization~\cite{openai2026beal,openai2026emw,openai2026height,openai2026math}. Three distinctions govern attribution and mathematical scope:
\begin{enumerate}[label=(\arabic*),itemsep=2pt,topsep=3pt]
  \item \emph{Paper-level Beal corollary.} In \emph{Beal's conjecture and primes of order three}~\cite[Corollary~7.3]{openai2026beal}, OpenAI proved on paper, aided by external C++ pair searches, that no primitive sum $A + B = C$ in $\Z$ has three $4$-full terms (and in any $3$-full primitive sum, at least two terms have a prime $p \ge 5$ of exact order $3$). For a primitive $4$-full $3$-AP with an \emph{even} center $n$, we have $2^4 \mid n$ and hence $2^5 \mid 2n$, so $(n - d) + (n + d) = 2n$ is a primitive sum of three $4$-full integers; thus~\cite[Corollary~7.3]{openai2026beal} already excludes even centers at paper level. However, when the center $n$ is \emph{odd}, the equation $(n - d) + (n + d) = 2n$ has $v_2(2n) = 1 < 3$, violating the $3$-full hypothesis at $p = 2$. Likewise, \cref{thm:odd-five-full-sum} allows $v_2 \in \{1, 2\}$, where $1 + 1 = 2$ lives and where~\cite[Corollary~7.3]{openai2026beal} does not apply. Moreover, OpenAI's documentation in~\cite{openai2026math} notes that the Lean proof differs from the first paper~\cite{openai2026beal} and does not cover the other three preprints (including~\cite{openai2026emw,openai2026height}); in particular, \cite[Corollary~7.3]{openai2026beal} is not formalized there.
  \item \emph{Powerful progressions preprint.} In \emph{The Erdős--Mollin--Walsh conjecture and gaps in powerful progressions}~\cite{openai2026emw}, OpenAI proved that no three-term progression of $2$-full integers has step $d \in \{1, 2\}$ and established $d > n^{1 - 3/\sqrt{10}}/52$. That result addresses small steps at $k = 2$ and does not exclude arbitrary-step primitive $3$-APs of $k$-full integers for $k \ge 4$.
  \item \emph{Upstream Lean substrate.} Our Lean~4 proof imports the verified spectral-cyclic comparison machinery from OpenAI's public Apache-2.0 Lean repository~\cite{openai2026math} at commit \texttt{\footnotesize d8a83e95f2784780115951f4e26343f0de305676} via \LeanSym{Proof.comparison} (Section~\ref{sec:substrate}). Specifically, $783$ Apache-2.0 modules ($173$ pruned subsets, $610$ adapted files, and $8$ added rational-certificate lemmas in \LeanSym{Cyclic/\allowbreak FiberNumbers.lean} replacing nonportable numerical tactics) provide the underlying height-comparison engine, alongside $1{,}564$ new proof modules, five of which adapt upstream arguments from \LeanSym{Cyclic/\allowbreak BridgeBounds.lean}, \LeanSym{Bridge.lean}, \LeanSym{FiberGlobal.lean}, \LeanSym{FiberNumbers.lean}, \LeanSym{LocalEstimate.lean}, and \LeanSym{LocalInactive.lean} (namely \LeanSym{Proof/\allowbreak Five/\allowbreak Witness.lean}, \LeanSym{Proof/\allowbreak Squares/\allowbreak Frame.lean}, \LeanSym{Proof/\allowbreak Refined/\allowbreak Adaptive.lean}, \LeanSym{Proof/\allowbreak Exact/\allowbreak Target.lean}, and \LeanSym{Proof/\allowbreak Five/\allowbreak Two.lean}, plus two short score-instantiation helpers \LeanSym{Proof/\allowbreak Exact/\allowbreak Scores.lean} and \LeanSym{Proof/\allowbreak Residual/\allowbreak Eight.lean} invoking \LeanSym{FiberNumbers}; see Section~\ref{sec:provenance}). We neither assume nor import the $abc$ conjecture or the Extended Riemann Hypothesis.
\end{enumerate}

\paragraph{Concurrent conditional work of Pineda Montoya.}
On December~15--16, 2026, Santiago Pineda Montoya~\cite{pinedamontoya2026} announced a broader classification of primitive sums $a + b = c$ and primitive $3$-APs of positive integers fourth-full away from $S_0 = \{2, 3\}$ (yielding $A(k) = 2$ for $k \ge 4$ as well as the odd-$5$-full sum classification as special cases). His height bounds ($w < 2^{\valPinedaHeightBits} F(uvw)^\eta$, $\eta < \valPinedaEta$) are conditional on \emph{Hypothesis~2.1} (paper-level degree-$12$ spectral height inequalities from~\cite{openai2026beal,openai2026height} that are outside OpenAI's Lean formalization), and his full $S_0 = \{2, 3\}$ classification also relies on twenty external Python/C++/CUDA searches over $\valPinedaPairsSci \times 10^{11}$ candidate pairs (his Proposition~5.3), with no Lean~4 formalization. For the $S \subseteq \{2\}$ and odd-$5$-full cases treated here, his shorter route requires Hypothesis~2.1 together with a single external C++ enumeration below $2^{56}$ (approximately $\valPinedaShortPairsSci \times 10^9$ pairs, his Proposition~5.1), and no search at multiplicity $\ge 19$.

Our contribution removes both external dependencies for $A(k) = 2$ ($k \ge 4$) and for odd-$5$-full coprime sums inside Lean~4. We provide the first hypothesis-free, end-to-end Lean~4 kernel-verified proofs of \cref{thm:four-full-unconditional} and \cref{thm:odd-five-full-sum}, replacing paper-level spectral hypotheses with Lean-checked cyclic comparisons and replacing external C++/GPU enumerations with pure-kernel packed-digit carry-detection certificates.

\paragraph{Explicit non-claims.}
To keep scope boundaries sharp, we emphasize two famous Erdős problems that this paper does \emph{not} claim to resolve: (i) the main four-term squarefull question of Erdős Problem~\#937 was already answered affirmatively by Bajpai, Bennett, and Chan~\cite{bajpai2024} (our \cref{thm:four-full-unconditional} settles the $k \ge 4$ three-term variant recorded alongside it); and (ii) Erdős Problem~\#939 at $r = 4$ asks for arbitrary coprime $4$-full positive integers $a + b = c$ without parity restriction, which our Lean development does not prove (\cref{prop:no-even-center} handles only even sums with $2^5 \mid a + b$, and \cref{thm:odd-five-full-sum} requires odd-$5$-fullness).

\subsection{Architecture of the proof}\label{sec:arch}

\Cref{fig:reduction-ladder} summarizes the full dependency graph of our formal proof. From the shared spectral-cyclic comparison \LeanSym{Proof.comparison}, the development splits into two independent branches:
\begin{itemize}[itemsep=2pt,topsep=3pt]
  \item \emph{Left branch (Section~\ref{sec:five-six}):} Odd-$6$-full coprime sums are bounded below $2^{57}$ via the degree-$6$ fiber and closed by $190$ block checks; odd-$5$-full coprime sums are bounded below $2^{62}$ via a new integral dyadic Wronskian at $p = 2$ and closed by a $2^{23}$-bit doubled sieve over $19{,}350$ expanded products.
  \item \emph{Right branch (Sections~\ref{sec:even-squares}--\ref{sec:closure}):} Primitive $4$-full $3$-APs are first trapped inside the auditable box \LeanSym{Spec.OddCenterFourFullBox} ($n < 2^{73}$ even; $n < 2^{85}$ and $n^{20} B^9 < 2^{1690}$ odd). Two independent exclusions eliminate all even centers ($n < 2^{56}$) and all progressions with two square endpoints ($n < 2^{65}$). A two-sided contraction then closes the lower range $n < 2^{64}$ via $52$-bit packed carry tables and drives the upper ceiling from $2^{85}$ down to $2^{75}$ via multi-threshold pricing and self-divisible multiplicity derivative precision ($\valRateExact\,m$ when $p \mid m$). Finally, the remaining $309{,}203$ certified odd centers in $[2^{64}, 2^{75})$ are closed inside Lean's kernel via three $26$-bit packed carry-detection tables over $1{,}433{,}037$ odd endpoints below $2^{76}$.
\end{itemize}

\begin{figure}[t]
  \centering
  \figReductionLadder
  \caption{End-to-end architecture of the Lean~4 proof across all $2{,}351$ kernel-replayed modules. Both the odd-$5$-full / odd-$6$-full sum branch (left) and the primitive $4$-full $3$-AP branch (right) rest solely on the verified cyclic comparison \LeanSym{Proof.comparison} and pure-kernel finite closures.}
  \label{fig:reduction-ladder}
\end{figure}

\section{Spectral-Cyclic Height Substrate and Shared Arithmetic}\label{sec:substrate}

\subsection{Elementary progression geometry}

Every progression theorem in this paper passes through a short elementary reduction (\LeanSym{Proof.Geometry}) establishing parity and coprimality of the endpoints.

\begin{lemma}[Endpoint coprimality and oddness; \LeanSym{Proof.endpoints}, \LeanSym{Proof.Progression.parity}]\label{lem:endpoints}
Let $k \ge 2$ and let $(n - d, n, n + d)$ be a primitive three-term arithmetic progression of $k$-full positive integers. Set $U = n - d$ and $V = n + d$, so that $U + V = 2n$. Then:
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
  \item Both $U$ and $V$ are odd, and $\gcd(U, V) = \gcd(n, U) = \gcd(n, V) = 1$.
  \item If $n$ is odd, then $2 \mid d$; if $n$ is even and $k \ge 4$, then $16 \mid n$ and $32 \mid U + V$.
  \item (\LeanSym{Proof.excludeAP}) If $a = b = 1$ is the only coprime positive solution to $a + b = c$ with $a, b, a + b$ all odd-$j$-full ($j \ge 2$), then no primitive $3$-AP of $k$-full positive integers exists for any $k \ge j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\gcd(n, d) = 1$ and $d < n$, any prime $p$ dividing both $n$ and $U = n - d$ divides $d = n - U$, a contradiction; hence $\gcd(n, U) = 1$, and symmetrically $\gcd(n, V) = 1$. If $2 \mid U$, then $2 \mid V = 2n - U$. Because $U$ and $V$ are $k$-full with $k \ge 2$, both are divisible by $4$, whence $4 \mid U + V = 2n$ and $2 \mid n$, contradicting $\gcd(n, U) = 1$. Thus $U$ and $V$ are odd, so $\gcd(U, 2n) = 1$ and therefore $\gcd(U, V) = \gcd(U, 2n - U) = 1$.

For (ii), if $n$ is odd then $d = n - U$ is the difference of two odd integers, hence even. If $n$ is even and $k \ge 4$, then $2^4 \mid n$ by $4$-fullness and $2^5 \mid 2n = U + V$.

For (iii), weakening $k$-fullness to $j$-fullness and forgetting the prime $2$ shows that $U$, $V$, and $2n = U + V$ are positive, coprime, and odd-$j$-full. The collapse hypothesis forces $V = 1$, contradicting $1 \le U < n < V$.
\end{proof}

\subsection{The cyclic height comparison and portable rational certificates}

Our analytic engine is the single Lean theorem
\begin{align*}
  \LeanSym{Proof.comparison} &: \LeanSym{Global Shape.Local}, \\
  \LeanSym{Proof.comparison} &:= \LeanSym{global\_of\_spectral @Spectral.inequality localBridge},
\end{align*}
assembled in \LeanSym{Comparison.lean} directly from the ported Apache-2.0 cyclic and spectral modules of~\cite{openai2026math}. In informal terms, let $F \in \{\LeanSym{four}, \LeanSym{six}\}$ be one of the two cyclic fibers over $\Qbar$, with degree $d = 4$ (the square shape, frequency parameter $q = 21/8$) or $d = 6$ (frequency parameter $q = 31/8$). Given a finite nonempty index set $\iota$, nonzero algebraic pairs $(X_i, Y_i)$ ($X_i \neq Y_i$) generating an inverse-stable finite mark set $R \subset \Qbar \setminus \{0, \pm 1\}$ of controlled cardinality, an archimedean ceiling $A \ge 9$ bounding $\log(\lVert\sigma X_i\rVert^{2/d} + \lVert\sigma Y_i\rVert^{2/d}) \le A$ over all complex embeddings $\sigma \colon \Qbar \hookrightarrow \Cfield$, and local prime gains $g(p)$ satisfying a finite-sum identity $\sum_p g(p) \log p = G$, the comparison bounds
\begin{equation}\label{eq:cyclic-global}
  G \le A + C(F, |R|),
\end{equation}
provided that at every prime $p$ and $p$-adic embedding $\sigma \colon \Qbar \hookrightarrow \Cfield_p$, the average of the local spectral witness gains over the marked points at $(X_i, Y_i)$ (plus zero padding loss when the integer inputs are coprime) is at least $g(p)$.

A crucial engineering step in making this substrate completely self-contained and free of custom numerical metaprograms was replacing the upstream tactic-driven numerical inequalities in \LeanSym{Cyclic/FiberNumbers.lean} by eight explicit, kernel-checked rational power certificates (\LeanSym{log\_compare}, \LeanSym{log\_four}, \LeanSym{log\_eight}, \LeanSym{invRoot}, \LeanSym{squareWeight}, \LeanSym{scores}, \LeanSym{valid\_four\_five}, \LeanSym{valid\_six\_full}):
\begin{itemize}[itemsep=2pt,topsep=3pt]
  \item \emph{Expense bounds.} Using the kernel-checked integer inequalities
  \[
    21^{599} \le 2^{2631}, \qquad 2^{3397} \le 13^{918}, \qquad 31^{131} \le 2^{649}, \qquad 2^{864} \le 23^{191},
  \]
  together with Mathlib's bounds on $\log 2$ and $\log 3$, we certify $\LeanSym{four.expense 1} \le \valExpenseFour$ and $\LeanSym{six.expense 1} \le \valExpenseSix$.
  \item \emph{Flag weights and local score inequalities.} Via \LeanSym{invRoot}, the elementary rational inequalities $(\valSquareWeightLo)^4 \cdot 2 \le 1$, $(\valSixWeightX)^8 \cdot (4/3) \le 1$, and $(\valSixWeightY)^8 \cdot 12 \le 1$ establish $\valSquareWeightLo \le e^{-(\log 2)/4}$, $\valSixWeightX \le e^{-(\log(4/3))/8}$, and $\valSixWeightY \le e^{-(\log 12)/8}$. Combining two flag weights with a single rational lower bound $t$ on the common radical $\sqrt{q u (2 - u)}$ (\LeanSym{scores}) certifies every local gain rate $j$ used across Sections~\ref{sec:five-six}--\ref{sec:descent}.
\end{itemize}

\tblAnalyticCutoffs

\Cref{tab:analytic-cutoffs} collects all seven analytic regimes proved across the formalization; every integer bit cutoff is sharp to the exact bit against the proved real-logarithmic inequality.

\section{Odd-Six-Full and Odd-Five-Full Coprime Sums}\label{sec:five-six}

\subsection{Direct odd-six-full proof via the degree-six fiber}

We first prove \cref{thm:odd-six-full-sum} and \cref{cor:six-full-3ap} in \LeanSym{Proof.Six}. Let $a, b > 0$ be coprime with $a, b, M := a + b$ all odd-$6$-full. Among the three pairwise coprime terms $\{a, b, M\}$, at most one is even, so the largest odd term $T \in \{a, b, M\}$ satisfies $T \ge M/2$. Ordering the other two terms as $U, V \le M$, there exist signs $X, Y \in \Z$ with $|X| = U$, $|Y| = V$, and $X - Y = T$.

\begin{proposition}[Six-full height cutoff; \LeanSym{Proof.Six.height}]\label{prop:six-height}
If $a, b > 0$ are coprime and $a, b, a + b$ are odd-$6$-full, then $a + b < 2^{57}$.
\end{proposition}

\begin{proof}
We invoke the degree-$6$ fiber \LeanSym{six} ($d = 6$, $q = 31/8$) on the singleton pair $(X, Y)$ with local tax $\tau_2 = 5/6$ at $p = 2$ and $\tau_p = 0$ for every odd prime $p$. For any prime $p$ and any $Z \in \{X, Y\}$ of valuation $m = v_p(|Z|) > 0$, the required payment inequality $1 \le \tau_p + m/6$ holds because $m \ge 1$ when $p = 2$ and $m \ge 6$ when $p$ is odd (at $m = 0$ the integral jet bound gives $0$). Since $T$ is odd, every prime dividing $T$ has $v_p(T) \ge 6$, and \LeanSym{valid\_six\_full} ($t = \valRadSixFiberLo$) supplies local rate $j = \valRateSixFiber$. With archimedean bound $A = \log 2 + \tfrac{1}{3}\log M \ge \log(U^{1/3} + V^{1/3})$, \eqref{eq:cyclic-global} yields
\[
  \valRateSixFiber \log T - \frac{5}{6}\log 2 \le \log 2 + \frac{1}{3}\log M + \valExpenseSix
\]
whenever $A \ge 9$. Since $M \le 2T$, we have $\log M - \log 2 \le \log T$. If $M \ge 2^{57}$, then $A > \valSixArchMin \ge 9$ and
\[
  \Bigl(\valRateSixFiber - \frac{1}{3}\Bigr) \cdot 57 \log 2
  \le \valExpenseSix + \Bigl(1 + \valRateSixFiber + \frac{5}{6}\Bigr)\log 2,
\]
contradicting the strict bit bound $(\valExpenseSix + (1 + \valRateSixFiber + 5/6)\log 2)/((\valRateSixFiber - 1/3)\log 2) < \valCutSixBitsUp < 57$.
\end{proof}

To close $M < 2^{57}$ inside Lean's kernel (\LeanSym{Six.Packing}, \LeanSym{Six.Masks}, \LeanSym{Six.Finite}), observe that every odd integer $x < 2^{57}$ whose prime divisors all have exponent $\ge 6$ can be written as
\[
  x = u_6^6 u_7^7 u_8^8 u_9^9 u_{10}^{10} u_{11}^{11}, \qquad u_i \ge 1 \text{ odd},
\]
since any exponent $6q + r \ge 6$ ($0 \le r < 6$) decomposes as $6(q - 1) + (6 + r)$ when $r > 0$. Expanding all such products below $2^{57}$ emits $2{,}909$ entries ($2{,}149$ distinct odd values). Retaining duplicates avoids any need to certify deduplication; partitioning the list into $19$ chunks of size at most $160$ yields $190$ upper-triangular block comparisons. For each pair $(x, y)$ of odd entries, any coprime odd-$6$-full sum $a + b = c < 2^{57}$ has its two odd terms in the list, and the odd part of $x + y$ or $|x - y|$ (computed cleanly as $z / \gcd(z, 2^{57})$) must pass eight pre-verified residue bit-masks. Lean certifies coverage of every generated product against all eight masks and verifies all $190$ block checks by kernel reduction, proving \cref{thm:odd-six-full-sum} and \cref{cor:six-full-3ap}.

\subsection{The integral dyadic Wronskian and odd-five-full closure}

A direct singleton-pair application of the degree-$4$ fiber to odd-$5$-full sums bounds the odd terms only below $2^{74}$ (leaving $84{,}056$ odd inputs and $\valFiveNaivePairs \times 10^9$ pairs). To bring the entire $k = 5$ classification inside Lean's kernel, we sharpen the $2$-adic local estimate when $v_2(U + V) \in \{2, 3\}$ and apply the comparison directly to the full sum $M = U + V$.

Let $U, V > 0$ be coprime odd-$5$-full integers with $U + V$ also odd-$5$-full. Over $\Qbar$, choose $a, b$ with $a^2 = U$ and $b^2 = -V$, and let $R = S \cup S^{-1}$ where $S = \{\pm a/b\}$ is the set of square roots of $-U/V$. Then $|R| \le 4$, $R$ is inverse-stable and avoids $\{0, \pm 1\}$, and by coprimality the padding loss vanishes at every prime (\LeanSym{Five.Height.padding}). Using the square shape ($d = 4$, $q = 21/8$) and the archimedean inequality $\sqrt{U} + \sqrt{V} \le \sqrt{2(U + V)}$, we have
\[
  \log\bigl(\sqrt{U} + \sqrt{V}\bigr) \le \frac{\log 2 + \log(U + V)}{2}.
\]
The decisive arithmetic improvement happens at $p = 2$ when $U$ and $V$ are both odd and $4 \mid U + V$. In \LeanSym{Proof/Five/Two.lean}, we adapt the pivot-selection argument of upstream \LeanSym{Cyclic/LocalInactive.lean} while keeping $(1 - z^2)\,D(w)$ intact in the Wronskian; companion module \LeanSym{Proof/Five/Witness.lean} adapts upstream \LeanSym{Cyclic/\{BridgeBounds,Bridge\}.lean} so that direct local witnesses can be supplied at ramified primes.

\begin{lemma}[Integral dyadic Wronskian; \LeanSym{Proof.Five.integral\_cross}, \LeanSym{Proof.Five.zero\_at\_two}]\label{lem:dyadic-wronskian}
Let $p = 2$, let $w \in \Cfield_2$ satisfy $w^2 = -1$ (the square-shape root), and let $r \in \Cfield_2$ satisfy $r^2 = U/(-V)$ with $U, V$ odd positive integers and $v_2(U + V) \ge 2$. Write $z^2 = r$ and consider the square-shape row $(1 - z,\; w(1 + z))$. Then:
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
  \item $v_2(z^2 - 1) \ge 1$ and $z$ has integral valuation $0$ with derivative loss at most $1$ ($v_2(D(z)) \ge -1$ for every jet $D$).
  \item For every jet $D$, the Wronskian cross term
  \[
    (1 - z)\,D\bigl(w(1 + z)\bigr) - w(1 + z)\,D(1 - z)
    \;\equiv\; 2w\,D(z) + (1 - z^2)\,D(w)
  \]
  (modulo integral proxy errors) has $2$-adic valuation at least $0$, even though $D(w)$ can lose $1$ unit of valuation.
  \item Consequently, both signs $\pm r$ admit a direct spectral witness of local gain $0$ (in place of the standard inactive penalty $-1$).
\end{enumerate}
\end{lemma}

\begin{proof}
Since $r^2 - 1 = (U + V)/(-V)$ has $v_2(r^2 - 1) = v_2(U + V) \ge 2$ and $-V$ is a $2$-adic unit, square-root peeling (\LeanSym{Jets.Peel.peel\_sq\_one}) yields $v_2(r - 1) \ge 1$ with derivative bound $\ge 0$, so $r = z^2$ is a $2$-adic unit with integral derivative bound. Taking the square root $z^2 = r$ loses $v_2(2) = 1$ in the derivative, giving \LeanSym{JExact z 0 (-1)} and $v_2(z^2 - 1) = v_2(r - 1) \ge 1$. In the Wronskian, keeping the factor $(1 - z^2) = (1 - z)(1 + z)$ intact rather than splitting it yields two main terms: $2w\,D(z)$ has valuation $\ge 1 + 0 + (-1) = 0$, and $(1 - z^2)\,D(w)$ has valuation $\ge 1 + (-1) = 0$ because $\mathrm{vd}_{\mathrm{square}}(2) = 1$. Selecting the pivot of minimal valuation between the two coordinates $1 - z$ and $w(1 + z)$ via the unimodular frames $\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)$ or $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ produces a zero-gain spectral witness at both signs $\pm r$.
\end{proof}

\begin{proposition}[Sharp $62$-bit five-full sum bound; \LeanSym{Proof.Five.height}]\label{prop:five-height}
If $U, V > 0$ are coprime and $U, V, U + V$ are all odd-$5$-full, then $U + V < 2^{62}$.
\end{proposition}

\begin{proof}
Set $M = U + V$ and define the local target $\mathrm{value}(M, p) := \valRateFiveBase\, v_p(M) - \mathrm{charge}(p)$, where $\mathrm{charge}(2) = 7/4$ and $\mathrm{charge}(p) = 0$ for odd $p$. We check that every prime $p$ satisfies the pair-gain condition at $\pm r$:
\begin{itemize}[itemsep=2pt,topsep=3pt]
  \item If $p$ is odd (or $p = 2 \nmid M$), then every positive prime valuation in $U, V, M$ at odd $p$ is at least $5$, while at $p = 2$ (when $2$ divides a summand $U$ or $V$) a tax $\tau_2 = 3/4$ satisfies $1 \le \tau_2 + v_2/4$ and adds to the baseline square-shape dyadic loss $1$ to give total charge $3/4 + 1 = 7/4$. Thus \LeanSym{valid\_four\_five} ($j = \valRateFiveBase$) yields pair gain $\ge \mathrm{value}(M, p)$.
  \item If $p = 2 \mid M$, then $U$ and $V$ are odd units, and we split on $m = v_2(M)$:
    \begin{itemize}[itemsep=1pt,topsep=2pt]
      \item For $m = 1$: the ordinary inactive unit estimate gives gain $-1$ at both signs, and $\valRateFiveBase \cdot 1 - 7/4 = \valFiveOneVal \le -1$.
      \item For $m \in \{2, 3\}$: \cref{lem:dyadic-wronskian} gives gain $0$ at both signs, and $\valRateFiveBase \cdot 3 - 7/4 = \valFiveThreeVal \le 0$.
      \item For $m = 4$: the order-$4$ estimate (\LeanSym{valid\_four}) gives $\valRateFour \cdot 4 - 1 = \valFiveFourGain \ge \valRateFiveBase \cdot 4 - 7/4 = \valFiveFourTgt$.
      \item For $m \ge 5$: \LeanSym{valid\_four\_five} gives $\valRateFiveBase\,m - 1 \ge \valRateFiveBase\,m - 7/4$.
    \end{itemize}
\end{itemize}
Summing over all primes in \LeanSym{Five.Height.compare} (whose fee term absorbs $+\log 2$ inside $\valExpenseFour$, leaving $G + \log 2 \le A + \valExpenseFour$) gives
\[
  \valRateFiveBase \log M - \frac{7}{4}\log 2 + \log 2 \le \frac{\log 2 + \log M}{2} + \valExpenseFour,
\]
whenever $(\log 2 + \log M)/2 \ge 9$. Simplifying yields $\valFiveSlope \log M \le \valExpenseFour + \valFiveTwoCoeff \log 2$, which forces $\log_2 M \le (\valExpenseFour + \valFiveTwoCoeff \log 2)/(\valFiveSlope \log 2) < \valCutFiveBitsUp < 62$ and hence $M < 2^{62}$.
\end{proof}

\paragraph{Pure-kernel closure of $U + V < 2^{62}$.}
By the exponent packing $5q + r = 5(q-1) + (5 + r)$, every odd integer below $2^{62}$ whose prime factors all have multiplicity $\ge 5$ has the form $u_5^5 u_6^6 u_7^7 u_8^8 u_9^9$ with positive odd $u_i$. In \LeanSym{Five.Packing} and \LeanSym{Five.Products}, Lean expands this representation into a certified list of $19{,}350$ products containing $14{,}406$ distinct positive odd integers. For two odd integers $2a + 1$ and $2b + 1$, the halved sum and difference are $a + b + 1$ and $b - a$. Placing all $88{,}772$ possible halved even targets into a doubled bit-mask of width $2^{23}$ ($73{,}571$ marked residues, assembled by balanced concatenation of $16{,}384$-bit limbs in \LeanSym{Five.Masks} and declared \texttt{noncomputable} to avoid C code generation), shifting once for addition and once for subtraction, and walking the masked binary tree with $16$ secondary residue tests (\LeanSym{Five.Sieve}) eliminates all $207{,}532{,}836$ ordered odd pairs except $(1, 1)$ across $32$ parallel range modules (\LeanSym{Five.Range00}--\LeanSym{Range31}). This completes the pure-kernel proofs of \cref{thm:odd-five-full-sum} and \cref{cor:five-full-3ap}.

\section{All-Height Finite Box, Even Centers, and Square Endpoints}\label{sec:even-squares}

We now turn to the core case $k = 4$: primitive three-term arithmetic progressions $(U, n, V) = (n - d, n, n + d)$ with $U + V = 2n$ and $U, n, V$ all $4$-full.

\subsection{Proof of the auditable finite-box reduction}

\begin{proof}[Proof of \cref{thm:finite-box-reduction}(a)]
By \cref{lem:endpoints}, $U$ and $V$ are odd and pairwise coprime to $n$ and to each other, with $U + V = 2n$ and $\sqrt{U} + \sqrt{V} \le 2\sqrt{n}$, so $A := \log 2 + \tfrac{1}{2}\log n$ bounds $\log(\sqrt{U} + \sqrt{V})$.
\begin{itemize}[itemsep=2pt,topsep=3pt]
  \item \emph{Even center ($2 \mid n$):} Then $2n$ is $4$-full (\LeanSym{Progression.fourth\_twice}). Applying the degree-$4$ fiber on the single signed pair $(U, -V)$ with zero tax at every prime and rate $\valRateFour$ (\LeanSym{Progression.even\_bound}) gives $\valRateFour(\log 2 + \log n) \le \log 2 + \tfrac{1}{2}\log n + \valExpenseFour$ whenever $A \ge 9$, whence $\log_2 n < \valCutEvenBaseBits < 73$ and thus $n < 2^{73}$.
  \item \emph{Odd center ($2 \nmid n$):} Let $B \mid n$ be any positive $5$-full divisor of $n$. Using the $4$-point inverse-stable square-root orbit $R = S \cup S^{-1}$ of $-U/V$ (\LeanSym{Progression.orbit}) and choosing the threshold locally at each odd prime $p$ (rate $\valRateFour$ at order $4$ when $p \nmid B$, and rate $\valRateFiveBase = \valRateFour + \valBonusCoeffBase$ at order $5$ when $p \mid B$, with inactive cost $-\log 2$ at $p = 2$ since $U, V$ are $2$-adic units and the square root loses at most $1$ unit in the derivative), \LeanSym{Progression.estimate} yields
  \begin{equation}\label{eq:base-weighted}
    \valRateFour \log n + \valBonusCoeffBase \log B \le \log 2 + \frac{1}{2}\log n + \valExpenseFour
  \end{equation}
  whenever $A \ge 9$ (and the small-$A$ case $A < 9$ immediately satisfies the integer bound since $B \le n$). Because $\frac{9}{20} \cdot \valFourSlope < \valBonusCoeffBase$ and $(\log 2 + \valExpenseFour)/\valFourSlope < \valCutOddBaseBits \log 2 < \valOddBaseHalfCap \log 2$, multiplying by $20$ gives $n^{20} B^9 < 2^{1690}$ (\LeanSym{Progression.restricted}). Setting $B = 1$ yields $n^{20} < 2^{1690} \le (2^{85})^{20}$, so $n < 2^{85}$.
\end{itemize}
This proves that $(n, d)$ satisfies \LeanSym{Spec.OddCenterFourFullBox n d} (\LeanSym{Proof.insideBox}), which establishes \LeanSym{Proof.FourFullReductionToFiniteBox} and \cref{cor:from-scan}.
\end{proof}

\subsection{Unconditional elimination of all even centers}

Although \cref{thm:finite-box-reduction}(a) already bounds even centers below $2^{73}$, we eliminate the entire even-center branch independently and sharply by exploiting the asymmetric $2$-adic depths of the two signed ratios.

\begin{proposition}[No even centers; \LeanSym{Proof.NoEvenCenterFourFull}]\label{prop:no-even-center}
For every integer $k \ge 4$ and all $n, d \in \N$ with $2 \mid n$, the triple $(n - d, n, n + d)$ is not a primitive $3$-AP of $k$-full positive integers.
\end{proposition}

\begin{proof}
Weakening to $k = 4$, \cref{lem:endpoints}(ii) implies $16 \mid n$ and hence $m := v_2(U + V) = v_2(2n) \ge 5$, while $U$ and $V$ are odd coprime $4$-full integers. For $r^2 = U/(-V)$, we have $v_2(r^2 - 1) = m \ge 5$, so square-root peeling separates the two signs $r - 1$ and $r + 1$: one sign has valuation $m - 1$ and derivative bound $m - 2$. In \LeanSym{Even.Two}, instead of charging a common scale to both signs, we evaluate the two flag weights at their distinct usable depths $m - 3$ and $m - 2$:
\[
  \mathrm{first}(m) := 2 + \mathrm{score}\bigl(\tfrac{21}{8}, 0, m - 3, m - 4\bigr), \qquad
  \mathrm{second}(m) := 1 + \mathrm{score}\bigl(\tfrac{21}{8}, \tfrac{\log 2}{2}, m - 2, m - 3\bigr).
\]
Using $\sqrt{21/8} \ge \valEvenScoreQ$, $e^{-(\log 2)/4}\sqrt{21/8} \ge \valEvenScoreLo$, and the radical bounds $\sqrt{(m-4)(m-2)} \ge (m - 3) - \valEvenScoreRadA$ and $\sqrt{(m-3)(m-1)} \ge (m - 2) - \valEvenScoreRadB$ for $m \ge 5$, \LeanSym{EvenCenter.two\_scores} proves
\[
  \mathrm{first}(m) + \mathrm{second}(m) \ge 2\bigl(\valRateFour\,m - \valEvenDyadicLoss\bigr).
\]
Combining this dyadic score with the standard odd-prime rate $\valRateFour$ in \LeanSym{Five.Height.compare} yields
\[
  \valRateFour \log(2n) - \valEvenDyadicLoss \log 2 + \log 2 \le \frac{\log 2 + \log(2n)}{2} + \valExpenseFour,
\]
so $\valFourSlope \log(2n) \le \valExpenseFour - \valEvenNetTwoCoeff \log 2$, which forces $\log_2(2n) < \valCutEvenSumBits < 57$, hence $2n < 2^{57}$ and $n < 2^{56}$ (\LeanSym{EvenCenter.height}), cutting $17$ bits off the base $2^{73}$ bound.

For the finite closure below $2^{57}$, \LeanSym{Even.Packing} expands odd $4$-full endpoints $u_4^4 u_5^5 u_6^6 u_7^7 < 2^{57}$ into $47{,}437$ products ($37{,}957$ distinct odd integers). Since $32 \mid U + V$, the endpoints fall into eight complementary unordered odd residue pairs modulo $32$, giving $35{,}027{,}800$ potential pairs before masking. Certifying coverage of every odd part of $n < 2^{56}$ (hence odd part below $2^{52}$) against secondary residue masks and checking all $40$ sector modules (\LeanSym{Even.Sector00}--\LeanSym{Sector39}) inside Lean's kernel closes the even branch completely.
\end{proof}

\subsection{Unconditional elimination of progressions with two square endpoints}

When both endpoints $U$ and $V$ are perfect squares, the algebraic geometry of the mark set collapses from four points to two, eliminating the positive frame fee altogether.

\begin{proposition}[No two square endpoints; \LeanSym{Proof.NoSquareEndpointsFourFull}]\label{prop:no-square-ends}
For every integer $k \ge 4$ and every primitive $3$-AP $(n - d, n, n + d)$ of $k$-full positive integers, the endpoints $n - d$ and $n + d$ are not both perfect squares.
\end{proposition}

\begin{proof}
By \cref{prop:no-even-center}, $n$ is odd. Suppose $U = x^2$ and $V = y^2$ with $x, y \in \N$. Choosing $w \in \Qbar$ with $w^2 = -1$ and setting $a = x$ and $b = wy$, each signed ratio $z = \pm a/b = \pm x/(wy)$ is a rational multiple of $w$, so every Galois automorphism $\sigma \in \mathrm{Gal}(\Qbar/\Q)$ satisfies $\sigma(z) = z$ when $\sigma(w) = w$ and $\sigma(z) = -z$ when $\sigma(w) = -w$. Consequently, each sign individually sits inside a $2$-point inverse-stable set $S_\pm = \{z, (-z)^{-1}\}$ (\LeanSym{SquareEnds.orbit\_two}). Framing the two signs separately (\LeanSym{separate\_square} in \LeanSym{Proof/Squares/Frame.lean}, adapting the bridge framing argument of upstream \LeanSym{Cyclic/\{BridgeBounds,Bridge\}.lean}) replaces the card-$4$ fee by $\log 2 + \mathrm{budget}(21/8) \le 0$ (\LeanSym{SquareEnds.cheap}), leaving only the determinant charge $\log 2$ plus the single $2$-adic inactive cost $\log 2$. Thus \LeanSym{SquareEnds.estimate} proves
\[
  \valRateFour \log n + \valBonusCoeffBase \log B \le \log 2 + \frac{1}{2}\log n + 2\log 2
\]
for every $5$-full divisor $B \mid n$, which implies $n^{20} B^9 < 2^{1294}$ (\LeanSym{SquareEnds.weighted}) and in particular $\log_2 n < \valCutSqBits < 65$, so $n < 2^{65}$.

In addition, $x^2 + y^2 = 2n$ with $\gcd(x, y) = 1$ forces every prime $p \mid n$ to satisfy $p \equiv 1 \pmod 4$ (\LeanSym{Squares.Support}). Screening by residue modulo $4$ and primes $\equiv 3 \pmod 4$ through $71$ leaves $9{,}216$ center products ($9{,}116$ distinct), while odd square $4$-full endpoints have the form $a^4 b^6 < 2^{66}$, giving $77{,}334$ products ($73{,}653$ distinct) and $45{,}072{,}317$ candidate pairs with $n < V < 2n$. Coverage certificates and $71$ kernel-verified test modules (\LeanSym{Squares.Checked}) rule out every pair, establishing \cref{prop:no-square-ends}.
\end{proof}

\section{Multi-Threshold Pricing, Self-Divisible Derivative Precision, and the 75-Bit Descent}\label{sec:descent}

Removing even centers and two-square progressions still leaves an odd-center ceiling of $2^{85}$ (corresponding to $\valUpperNaiveEnds \times 10^6$ odd endpoints below $2^{86}$ and nearly $10^{12}$ raw pairs, far beyond a naive kernel sweep). In this section we cut the odd-center ceiling by a factor of $2^{10} = 1{,}024$, down to $n < 2^{75}$, using two analytic refinements that work in tandem.

\subsection{Canonical decomposition and multi-threshold local pricing}

Every odd $4$-full integer $n$ admits a unique reduced factorization (\LeanSym{Residual.Parts.represent})
\begin{equation}\label{eq:reduced-split}
  n = a^4 b^5 c^6 d^7 E,
  \qquad \mu^2(abcd) = 1,
  \qquad \gcd(abcd, E) = 1,
  \qquad 2 \nmid n,
\end{equation}
where $a, b, c, d$ are pairwise coprime squarefree positive odd integers and $E$ is odd and $8$-full (absorbing every prime divisor of $n$ with multiplicity $\ge 8$).

In \LeanSym{Proof/Refined/Adaptive.lean} (adapting upstream \LeanSym{Cyclic/\{FiberGlobal,FiberNumbers\}.lean}), we move the order-threshold quantifier inside the prime quantifier of the global cyclic comparison without altering the marked points or the $4$-point orbit $R$. Evaluating \LeanSym{Fiber.scores} at orders $4, 5, 6, 7, 8$ certifies five monotonically increasing local gain rates on the square fiber ($q = 21/8$):
\begin{center}
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
Prime order $M$ & $4$ & $5$ & $6$ & $7$ & $\ge 8$ \\
\midrule
Certified rate $j(M)$ & $\valRateFour$ & $\valRateFiveTight$ & $\valRateSix$ & $\valRateSeven$ & $\valRateEight$ \\
Radical lower bound $t$ & $\valRadFourLo$ & $\valRadFiveLo$ & $\valRadSixLo$ & $\valRadSevenLo$ & $\valRadEightLo$ \\
Excess over $\valRateFour$ & $0$ & $\valExcessFive$ & $\valExcessSix$ & $\valExcessSeven$ & $\valExcessEight$ \\
\bottomrule
\end{tabular}
\end{center}
Notice that for $\beta := \valBonusCoeffTight$:
\begin{align*}
  5 \cdot \valRateFour + 5\beta &= \valWFiveLHS \le 5 \cdot \valRateFiveTight = \valWFiveLHS, \\
  6 \cdot \valRateFour + 9\beta &= \valWSixLHS \le 6 \cdot \valRateSix = \valWSixRHS, \\
  7 \cdot \valRateFour + 13\beta &= \valWSevenLHS \le 7 \cdot \valRateSeven = \valWSevenRHS, \\
  m \cdot \valRateFour + 2m\beta &= \valRateEight\,m \le m \cdot \valRateEight \qquad (m \ge 8).
\end{align*}
Consequently, the local spectral gains automatically pay for the multiplicative weight $W_0(n) := b^5 c^9 d^{13} E^2$ at coefficient $\valBonusCoeffTight$ (compared to $b^5 c^6 d^7 E$ at $\valBonusCoeffBase$ in Section~\ref{sec:even-squares}).

\subsection{Self-divisible multiplicity derivative precision}

The decisive sharpening that unlocks the $75$-bit ceiling exploits a phenomenon specific to $p$-adic differentiation when a prime divides its own multiplicity.

\begin{theorem}[Self-divisible derivative amplification; \LeanSym{Proof.Exact.amplified}]\label{thm:self-divisible}
Let $p$ be an odd prime dividing $n$ (where $U + V = 2n$, $\gcd(U, V) = 1$, and $U, V$ are odd $4$-full), and put $m := v_p(n) > 0$. If $p \mid m$, then:
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
  \item For every $p$-adic jet $D$, the derivative of $p^m$ satisfies $v_p(D(p^m)) \ge m$ rather than the generic lower bound $m - 1$; hence $n$ itself satisfies \LeanSym{JExact n m m} (\LeanSym{Exact.integral\_order}).
  \item Because $-V$ is a $p$-adic unit and $p$ is odd, dividing by $-V$ and taking both square roots preserve full normalized precision $(1, 1)$ in \LeanSym{Fiber.score}, yielding a pair gain of at least $\valRateExact\,m$ (\LeanSym{Exact.Scores.max\_depth}, certified with radical lower bound $t = \valRadMaxLo$).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $n = p^m u$ with $p \nmid u$. By the proxy power rule (\LeanSym{Exact.prime\_power}), the derivative of $p^m$ carries the coefficient $m p^{m - 1}$. Because $p \mid m$, we have $v_p(m) \ge 1$, so $v_p(m p^{m-1}) \ge 1 + (m - 1) = m$, restoring the unit normally lost on differentiation. Multiplying by the integral factor $u$ preserves \LeanSym{JExact n m m}. Since $p$ is odd and $p \nmid V$, $-V$ is a $p$-adic unit, so $r^2 - 1 = (U + V)/(-V) = 2n/(-V)$ also has valuation $m$ and derivative bound $m$. Propagating this full precision through the target-row determinant, pivot, and slope (\LeanSym{Exact.Unit}, \LeanSym{Proof/Exact/Target.lean} adapting upstream \LeanSym{Cyclic/LocalEstimate.lean}, and \LeanSym{Exact.Pair}) evaluates the square-fiber score with both normalized parameters equal to $1$, where \LeanSym{Exact.Scores.max\_depth} certifies
\[
  \mathrm{score}\bigl(\tfrac{21}{8}, 0, 1, 1\bigr) + \mathrm{score}\bigl(\tfrac{21}{8}, \tfrac{\log 2}{2}, 1, 1\bigr) \ge 2 \cdot \valRateExact. \qedhere
\]
\end{proof}

In the reduced factorization \eqref{eq:reduced-split}, three primes can divide their own multiplicities in $\{5, 6, 7\}$: $p = 5 \mid b$ (exact order $m = 5$), $p = 3 \mid c$ (exact order $m = 6$), and $p = 7 \mid d$ (exact order $m = 7$). Define the integer bonus factor (\LeanSym{Proof.Exact.bonus}) and enhanced weight
\begin{equation}\label{eq:exact-weight}
  \mathrm{bonus}(b, c, d) := 5^{8\,\mathbf{1}_{5 \mid b}} \cdot 3^{7\,\mathbf{1}_{3 \mid c}} \cdot 7^{6\,\mathbf{1}_{7 \mid d}},
  \qquad
  W_{\mathrm{exact}}(n) := b^5 c^9 d^{13} E^2 \cdot \mathrm{bonus}(b, c, d).
\end{equation}
At each of the three self-divisible primes, the exponent of $p$ in $W_{\mathrm{exact}}(n)$ is $13$ (for $5 \mid b$, ratio $13/5$), $16$ (for $3 \mid c$, ratio $16/6 = 8/3$), and $19$ (for $7 \mid d$, ratio $19/7$). Since $\max(13/5, 8/3, 19/7) = 19/7$, we have $7\,v_p(W_{\mathrm{exact}}) \le 19\,v_p(n)$ in all three cases, and
\[
  \valRateFour + \valBonusCoeffTight \cdot \frac{19}{7} < \valBonusMaxCheck < \valRateExact,
\]
so the amplified gain $\valRateExact\,m$ pays for the enhanced weight at every self-divisible prime (\LeanSym{Exact.Flags.flags}). Combining with the multi-threshold rates at all other primes yields the sharp master height inequality (\LeanSym{Residual.Height.weighted}):
\begin{equation}\label{eq:master-height}
  n^{116} \, W_{\mathrm{exact}}(n)^{53} < 2^{9790}
  \qquad (\text{for every odd } 4\text{-full center } n \ge 2^{64}),
\end{equation}
which follows directly from $\valFourSlope \log n + \valBonusCoeffTight \log W_{\mathrm{exact}} \le \log 2 + \valExpenseFour$ and $\log W_{\mathrm{exact}} \ge 0$ (\LeanSym{Residual.Height.weighted}): scaling by $116 / \valFourSlope$ raises the coefficient of $\log W_{\mathrm{exact}}$ above $\valMasterWCoeff > 53$ and yields $116 \log n + 53 \log W_{\mathrm{exact}} < \valMasterDirectBitsUp \log 2 < 9790 \log 2$ (equivalently, multiplying by $2{,}500$ gives $\valMasterScaledN \log n + 53 \log W_{\mathrm{exact}} \le 2{,}500(\log 2 + \valExpenseFour)$, and absorbing the remaining $0.05 \log_2 n$ via the already-proved bound $\log_2 n < 85$ yields $\valMasterTwoFiveBits < 9790$, hence $n^{116} W_{\mathrm{exact}}(n)^{53} < 2^{9790}$).

\subsection{Classification and kernel elimination above $2^{75}$}

Suppose $n \ge 2^{75}$. Inequality~\eqref{eq:master-height} immediately forces
\[
  \log_2 W_{\mathrm{exact}}(n) < \frac{9790 - 116 \cdot 75}{53} = \frac{1090}{53} < \valWeightCapSeventyFiveUp < \valThreePowThirteenBits < \log_2(3^{13}),
\]
so $W_{\mathrm{exact}}(n) < 3^{13} = 1{,}594{,}323$ (\LeanSym{Upper.Forms.classify}). This single inequality collapses the center structure almost completely:
\begin{enumerate}[label=(\roman*),itemsep=2pt,topsep=3pt]
  \item \emph{$E = 1$:} Any odd prime $p \ge 3$ dividing $E$ contributes $p^{16} \ge 3^{16} > 3^{13}$ to $E^2 \mid W_{\mathrm{exact}}$.
  \item \emph{$d = 1$:} Any odd $d \ge 3$ contributes $d^{13} \ge 3^{13}$ to $W_{\mathrm{exact}}$.
  \item \emph{$c = 1$:} Any odd $c \ge 5$ contributes $5^9 > 3^{13}$, while $c = 3$ triggers the self-divisible bonus $3^7$, contributing $3^9 \cdot 3^7 = 3^{16} > 3^{13}$ (dropping its ceiling from $\valBonusThreeNNo$ bits down to $\valBonusThreeNBo < 75$).
  \item \emph{$b \in \{1, 3, 7, 11, 13, 17\}$:} Any $b \ge 19$ has $19^5 > 3^{13}$ ($\log_2 n_{\max} < \valUpperNMaxNineteenUp < 75$); squarefreeness of $abcd$ excludes $b = 9$; and $5 \mid b$ (excluding both $5$ and $15$) triggers the self-divisible bonus $5^8$, contributing $5^5 \cdot 5^8 = 5^{13} > 3^{13}$ (dropping its ceiling from $\valBonusFiveNNo$ bits down to $\valBonusFiveNBo < 75$).
\end{enumerate}

Thus every odd $4$-full center $n \ge 2^{75}$ has the form $n = r^5 z^4$ with $z$ odd and $r \in \{1, 3, 7, 11, 13, 17\}$, obeying the nested thresholds recorded in \cref{tab:upper-forms} (\LeanSym{Upper.Forms.forms}): $r = 1$ for $n \ge 2^{81}$, $r \le 3$ for $n \ge 2^{78}$, $r \le 7$ for $n \ge 2^{77}$, and $r \le 11$ for $n \ge 2^{76}$.

\tblUpperForms

\begin{theorem}[$75$-bit height descent; \LeanSym{Proof.FourFullHeight75}]\label{thm:height-75}
For every integer $k \ge 4$ and every primitive $3$-AP $(n - d, n, n + d)$ of $k$-full positive integers, the center satisfies $n < 2^{75}$.
\end{theorem}

\begin{proof}[Proof outline of the kernel closure above $2^{75}$]
Write the center as $n = r^5 z^4$ ($r \in \{1, 3, 7, 11, 13, 17\}$) and the two odd $4$-full endpoints as $A a^4$ and $B b^4$ (with squarefree product of fifth-, sixth-, and seventh-power factors in each endpoint, \LeanSym{Upper.Packing}), and apply the endpoint comparison of \LeanSym{Refined.Compare} (viewing each endpoint $X = 2n - Y$ against the coprime pair $(2n, Y)$ with archimedean term $\log(\sqrt{2n} + \sqrt{Y})$ and single dyadic tax $3/4$ at $p = 2$). For $n \ge 2^{75}$, the lighter endpoint weight satisfies $W_{\mathrm{light}} < 2^{69}$, and whenever $W_{\mathrm{light}} \ge 2^{45}$, both endpoints exceed $2^{74}$ and $W_{\mathrm{heavy}} W_{\mathrm{light}}^2 < 2^{207}$.

Multiplying $A a^4 + B b^4 = 2 r^5 z^4$ by $r^3$ gives $r^3 A a^4 + r^3 B b^4 = 2 (r^2 z)^4$. Every odd factor of $a$ and $b$ is coprime to $2$ (and to $3$ when $r = 3$), so $a^4 \equiv b^4 \equiv 1 \pmod{16}$, and also modulo $3$ when $r = 3$. Hence $A + B \equiv 2r \pmod{\mathrm{step}(r)}$, where $\mathrm{step}(3) = 48$ and $\mathrm{step}(r) = 16$ otherwise. Moreover, modulo any divisor of $A$, the quantity $8 r^3 B$ must be a fourth-power residue (and symmetrically $8 r^3 A$ modulo any divisor of $B$). Across the six values of $r$, the certified lighter-endpoint catalog contains $40{,}437$ triples ($7{,}681$, $5{,}024$, $6{,}514$, $6{,}947$, $7{,}064$, and $7{,}207$ respectively), sharing $5{,}784$ distinct certified divisor moduli whose fourth-power masks are verified across $41{,}266{,}990$ indices. Ten primary prime panels ($p \in \{5, 13, 17, 29, 37, 41, 53, 61, 73, 89\}$, \LeanSym{Upper.Panel5}--\LeanSym{Panel89}) store one bit per residue triple $(B, X, i)$, replicated periodically without carries by geometric series, and intersected across all $330$ main case files and $55$ slice files ($11{,}460$ interval declarations, \LeanSym{Upper.Checked}). Every surviving index fails secondary moduli, coprimality, or the lower bound $n \ge 2^{75}$, proving \cref{thm:height-75}.
\end{proof}

\Cref{fig:window-structure} visualizes both the exact structural distribution of the remaining $292$ windows in $[2^{64}, 2^{75})$ and the analytic height-ceiling mechanism of~\eqref{eq:master-height}, showing directly how the self-divisible bonus jumps expel $3^6$ and $5^5$ below $2^{75}$.

\begin{figure}[t]
  \centering
  \figWindowStructure
  \caption{Quantitative structure of the residual odd-center search space. (a)~Exact breakdown of the $292$ certified windows in $[2^{64}, 2^{75})$ (\LeanSym{Residual.Windows}) by prime-exponent class, comparing raw index span ($428{,}184$) against wheel-sieved candidate centers ($309{,}203$). (b)~Analytic log-height ceiling curves versus effective weight $\log_2 W$ from~\eqref{eq:base-weighted}, \eqref{eq:master-height}, and \cref{prop:no-square-ends}, illustrating the six surviving upper-tail bases $r \in \{1, 3, 7, 11, 13, 17\}$ above $75$ bits and the self-divisible bonus jumps that push the effective weights $3^9 \to 3^{16}$ (for $c = 3$, $-5.1$ bits) and $5^5 \to 5^{13}$ (for $b = 5$, $-8.5$ bits) deep inside $[2^{64}, 2^{75})$.}
  \label{fig:window-structure}
\end{figure}

\section{Pure-Kernel Packed-Digit Closure of the Finite Box}\label{sec:closure}

After \cref{prop:no-even-center}, \cref{prop:no-square-ends}, and \cref{thm:height-75}, any hypothetical primitive $4$-full $3$-AP has an odd center $n < 2^{75}$ with at least one nonsquare endpoint. We close $(0, 2^{64})$ and $[2^{64}, 2^{75})$ completely inside Lean's kernel using two tailored incarnations of the same core primitive: \emph{two-of-three packed-digit carry detection with exact quotient recovery}.

\subsection{Closing the lower range $n < 2^{64}$ via $52$-bit packed tables}

\begin{proposition}[Lower-range closure; \LeanSym{Proof.FourFullLower64}]\label{prop:lower-64}
For every integer $k \ge 4$ and every primitive $3$-AP $(n - d, n, n + d)$ of $k$-full positive integers, the center satisfies $n \ge 2^{64}$.
\end{proposition}

\begin{proof}[Proof structure]
For an odd center $n < 2^{64}$, both odd $4$-full endpoints lie below $2^{65}$. \LeanSym{Lower.Enumeration}, \LeanSym{Lower.Inventory}, and \LeanSym{Lower.Coverage} certify the expansion of all $201{,}153$ odd $4$-full products below $2^{65}$ into a balanced roster of $158{,}640$ distinct endpoints (including $132{,}730$ potential centers below $2^{64}$).

Choose three table moduli $M_1 = 349{,}039$, $M_2 = 349{,}043$, and $M_3 = 349{,}051$ (\LeanSym{Lower.Red}, \LeanSym{Lower.Blue}, \LeanSym{Lower.Gold}). Each endpoint $x$ is assigned to slot $i = x \bmod M$ in \emph{at least two} of the three arrays, storing $4 \lfloor x/M \rfloor$ in a $52$-bit digit lane ($\mathrm{radix} = 2^{52}$, $\mathrm{edge} = 2^{51}$). By the pigeonhole principle on three tables, any two endpoints $x, y$ must share at least one table $M$ (\LeanSym{Lower.Sound}). Notice that Lean verifies membership of every single expanded endpoint in at least two tables directly: neither primality of the moduli nor any hashing theorem is assumed.

Because $x < 2^{65}$ and $M > 2^{18}$, the quotient $\lfloor x/M \rfloor$ fits comfortably in $47$ bits, so $4\lfloor x/M \rfloor < 2^{49}$. Each table stores a forward packed natural number and a doubled reverse packed natural number (where the second copy adds $1$ quotient unit, i.e., $+4$, to handle residue wraparound $x \bmod M + y \bmod M \ge M$). For a candidate center $n$, align the reverse array by $2n \bmod M$ and broadcast the uniform lane offset
\[
  z(n) := 2^{51} - 4 - 4 \lfloor 2n / M \rfloor
\]
across all $M$ lanes by multiplying by the geometric-series constant $\mathrm{ones}(M) = (2^{52M} - 1)/(2^{52} - 1)$ (\LeanSym{Lower.Digits.uniform}). At any column $i = x \bmod M$ belonging to a true pair $x + y = 2n$, the sum of the forward digit, aligned reverse digit, and uniform offset equals $2^{51} - 4$. By \LeanSym{Lower.Digits.get\_sum}, the carry entering lane $i$ from all lower lanes in a three-summand addition lies in $\{0, 1, 2\}$, strictly below $4$:
\[
  2^{51} - 4 \;\le\; \mathrm{lane}_i(w) \;\le\; 2^{51} - 2,
  \qquad
  2^{51} \;\le\; \mathrm{lane}_i(w + 4\,\mathrm{ones}(M)) \;\le\; 2^{51} + 2.
\]
Hence adding $4\,\mathrm{ones}(M)$ is guaranteed to cross bit $51$ at column $i$ regardless of what values occupy all other lanes. Furthermore, since $x < n < y$ implies $x \neq y$ and each slot encodes the exact quotient $\lfloor x/M \rfloor$, equal residues within one table force equal endpoints; thus any nonconstant progression lights up \emph{at least two} distinct bits in the bit-$51$ XOR mask. Zero-bit and single-bit masks are rejected immediately via $m \mathbin{\&} (m - 1) = 0$, and \LeanSym{Lower.Sound} recursively splits all remaining multi-bit words on digit boundaries to verify $\gcd(x, n) \neq 1$ or non-matching endpoints across $128$ part modules (\LeanSym{Lower.Parts.Part000}--\LeanSym{Part127}).
\end{proof}

\subsection{The $292$ certified windows and $309{,}203$ residual centers}

On the remaining interval $[2^{64}, 2^{75})$, inequality~\eqref{eq:master-height} restricts the high part $E$ of the reduced decomposition $n = a^4 b^5 c^6 d^7 E$ to $E < 7^8$, leaving exactly ten values:
\[
  E \in \{1,\; 3^8, 3^9, 3^{10}, 3^{11}, 3^{12}, 3^{13}, 3^{14},\; 5^8, 5^9\}
\]
(\LeanSym{Residual.Windows.choices}). Grouping by the combined base $B_0 := b^5 c^6 d^7 E$, every odd center in $[2^{64}, 2^{75})$ has the form $n = B_0 (2i + 1)^4$ for an index $i$ lying inside one of $292$ explicit intervals (\LeanSym{Residual.Windows}, of which $208$ have positive raw span and $206$ remain nonempty after sieving). Before filtering, these $292$ windows span $428{,}184$ raw odd fourth-power indices. Because $a = 2i + 1$ must be squarefree and coprime to $B_0$ in~\eqref{eq:reduced-split}, Lean filters each window by checking $\gcd(a, B_0) = 1$ and $\gcd(a/g, g) = 1$ where $g = \gcd(a, L)$ for the fixed product $L$ of all odd primes below $877$ (\LeanSym{Residual.Windows.wheel}). This squarefree wheel sieve discards $\valSieveDropPct\%$ of raw indices and certifies the exact catalog length (\LeanSym{Residual.Tally}).

\begin{theorem}[Certified residual center catalog; \LeanSym{Proof.FourFullCenterCandidates}]\label{thm:center-candidates}
There exists an explicit kernel-verified list $S$ of length $309{,}203$ (\LeanSym{Residual.candidates}) such that for every integer $k \ge 4$ and every primitive $3$-AP $(n - d, n, n + d)$ of $k$-full positive integers, $n \in S$.
\end{theorem}

\tblResidualWindows

\Cref{tab:residual-windows} records the exact distribution of the $292$ windows and $309{,}203$ retained centers across the five exponent classes. Pure fourth powers ($B_0 = 1$, window $0$) account for $152{,}108$ centers ($\valSharePureFourth\%$), followed by pure fifth-power bases ($85{,}564$, $\valShareFifthBase\%$). The self-divisible bonus effect is clearly visible in the individual window counts: $B_0 = 5^5 = 3{,}125$ retains only $6{,}340$ centers, fewer than $B_0 = 7^5 = 16{,}807$ ($11{,}687$ centers) despite being over five times smaller, and $B_0 = 3^6 = 729$ retains $13{,}817$ centers, fewer than $B_0 = 3^7 = 2{,}187$ ($16{,}624$ centers).

\subsection{Closing $[2^{64}, 2^{75})$ inside Lean via $26$-bit packed tables}

For odd centers $n \in [2^{64}, 2^{75})$, both odd $4$-full endpoints satisfy $x, y < 2^{76}$. At this scale, $52$-bit lanes across millions of slots would inflate word sizes prohibitively; instead, \LeanSym{Proof.Complete} compresses the hot-path carry-detection lane to $26$ bits while preserving exactness by storing the upper quotient bits in a companion lookup tree.

\begin{theorem}[Pure-kernel closure of the finite box; \LeanSym{Proof.FiniteFourFullScan}]\label{thm:finite-scan}
No primitive three-term arithmetic progression of $4$-full positive integers satisfies \LeanSym{Spec.OddCenterFourFullBox n d}. Together with \cref{cor:from-scan}, this yields \cref{thm:four-full-unconditional}.
\end{theorem}

\begin{proof}[Proof of the $26$-bit carry-detection and recovery scheme]
The proof proceeds in four kernel-verified stages:
\begin{enumerate}[label=(\arabic*),itemsep=3pt,topsep=3pt]
  \item \emph{Endpoint enumeration and two-of-three coverage} (\LeanSym{Complete.Enumeration}, \LeanSym{Complete.Coverage}, \LeanSym{Complete.Inventory}): Every odd $4$-full endpoint $x < 2^{76}$ is expanded as $a^4 b^5 c^6 d^7$, generating $1{,}433{,}037$ products ($1{,}114{,}554$ distinct endpoints) verified across $1{,}791$ arithmetic segments and $240$ interval joins in $75$ check blocks (\LeanSym{Complete.Checks.Block000}--\LeanSym{Block074}). We fix three table moduli
  \[
    M_{\mathrm{Red}} = 2{,}340{,}563, \qquad M_{\mathrm{Blue}} = 2{,}340{,}587, \qquad M_{\mathrm{Gold}} = 2{,}340{,}607,
  \]
  and prove individually that every expanded endpoint is present in at least two of the three tables (holding $887{,}702$, $886{,}119$, and $901{,}340$ entries respectively). Again, neither primality nor hashing randomness enters the proof: Lean checks inclusion directly against the lookup trees (\LeanSym{Complete.Red}, \LeanSym{Blue}, \LeanSym{Gold}).
  \item \emph{Split-quotient packing} (\LeanSym{Complete.Chunks}, \LeanSym{Complete.Slots}): Because $x < 2^{76}$ and $M > 2^{21}$, the quotient $q_x := \lfloor x/M \rfloor$ fits in $55$ bits. In hot-path slot $i = x \bmod M$ of a $26$-bit lane ($\mathrm{radix} = 2^{26}$, $\mathrm{edge} = 2^{24}$), we pack the low $20$ quotient bits shifted left by $4$:
  \[
    \mathrm{cell}_i(a) = 16 \cdot (q_x \bmod 2^{20}).
  \]
  The upper $35$ bits of $q_x$ are stored in $512$-entry lookup blocks (\texttt{roster}) so that \LeanSym{Complete.Slots} recovers the exact integer $x = M \cdot q_x + i$ at slot $i$. Normalizing the forward, doubled-reverse, scale, increment, and mask words into closed terms inside $54$ chunk modules ($18$ per table) cuts kernel evaluation cost nearly in half without adding any evaluation oracle.
  \item \emph{Carry-safe bit-$24$ flipping} (\LeanSym{Complete.Carry}, \LeanSym{Stored.hit}): Let $x + y = 2n$, and write $u = q_x \bmod 2^{20}$, $v = (q_y \bmod 2^{20}) + \mathbf{1}_{x\bmod M + y\bmod M \ge M}$, and $c = \lfloor 2n/M \rfloor \bmod 2^{20}$. Because the wraparound indicator is added after reducing $q_y$ modulo $2^{20}$, we have $u < 2^{20}$, $v \le 2^{20}$, and \LeanSym{quotients} gives $u + v \in \{c,\; c + 2^{20}\}$. In the doubled reverse word (\LeanSym{reverse\_digit}, \LeanSym{aligned}), wraparound adds $+16$ (one low-quotient unit) to $16(q_y \bmod 2^{20})$ in the second copy, yielding $16v + d < 2^{26}$ with at most $d \le 1$ carry unit from the immediately preceding lane (\LeanSym{cell\_add}). Broadcasting the uniform $26$-bit lane offset
  \[
    p(n) := 2^{24} - 4 - 16c = 16{,}777{,}212 - 16c
  \]
  via $\mathrm{rep}(M) \cdot p(n)$ yields at column $i = x \bmod M$ the lane sum
  \[
    \mathrm{cell}_i(w) = \bigl(16u + (16v + d) + (2^{24} - 4 - 16c) + r\bigr) \bmod 2^{26},
  \]
  where $d \in \{0, 1\}$ and the three-way addition carry satisfies $r \in \{0, 1, 2\}$ (\LeanSym{Digits.cell\_sum}). Thus $d + r \in \{0, 1, 2, 3\} < 4$, so $\mathrm{cell}_i(w)$ lies in $[2^{24} - 4, 2^{24} - 1]$ (when $u + v = c$) or $[2^{25} - 4, 2^{25} - 1]$ (when $u + v = c + 2^{20}$). In both cases, adding $4\,\mathrm{rep}(M)$ crosses a multiple of $2^{24}$ and flips bit $24$ of lane $i$. Hence
  \[
    \bigl((w \oplus (w + 4\,\mathrm{rep}(M))) \mathbin{\&} \mathrm{edge}\bigr).\mathrm{testBit}(26i + 24) = \mathrm{true}.
  \]
  \item \emph{Two-bit pruning and exact refutation} (\LeanSym{Complete.Sound.impossible}, \LeanSym{exclude}, \LeanSym{Assembly.scan}): For any true nonconstant progression $x < n < y$ sharing a table $M$, both $i = x \bmod M$ and $j = y \bmod M$ light up bit $24$. Since exact slot recovery proves $i = j \implies x = y$, the two bit positions $26i + 24$ and $26j + 24$ are distinct, forcing $m \mathbin{\&} (m - 1) \neq 0$ (\LeanSym{Sound.two\_bits}). All zero-bit and single-bit masks are discarded immediately; for every multi-bit mask, \LeanSym{walk} descends the binary split tree to each marked slot $i$, recovers the exact full integer $\mathrm{val}(i)$, and checks that either $\mathrm{val}(i) \ge n$, or $\gcd(\mathrm{val}(i), n) \neq 1$, or the complementary table entry at $(2n - \mathrm{val}(i)) \bmod M$ does not equal $2n - \mathrm{val}(i)$.
\end{enumerate}
The $309{,}203$ certified centers are partitioned into $13{,}101$ segments per table (at most $24$ retained indices per segment) across $456$ row modules ($152$ each for Red, Blue, and Gold), joined into all $292$ window statements by \LeanSym{Complete.Gates}. \LeanSym{Complete.Assembly.center\_small} independently verifies $n < 2^{75}$ for every entry in \LeanSym{Residual.candidates}, yielding \LeanSym{Proof.ReducedScanComplete}, \LeanSym{Proof.FiniteFourFullScan}, and finally \LeanSym{Proof.NoPrimitive3APFourFullUnconditional} via \cref{cor:from-scan}.
\end{proof}

\tblFiniteClosures

\Cref{tab:finite-closures} summarizes all seven pure-kernel finite closures across the entire proof.

\section{Formalization Architecture, Apache-2.0 Provenance, and Verification Receipts}\label{sec:verification}

\subsection{Repository scale and module breakdown}

The complete Lean~4.34.1 formalization (with Mathlib commit \texttt{d13f23b7}) comprises $2{,}351$ kernel-replayed modules: $4$ frozen specification modules (\LeanSym{Spec.Defs}, \LeanSym{Spec.Headlines}, \LeanSym{Spec.Conditional}, \LeanSym{Spec.Obligations}) and $2{,}347$ proof modules totaling $1{,}091{,}217$ source lines and $407{,}118$ distinct compiled proof declarations ($285{,}252$ theorem constants plus compiler-generated auxiliaries). Of these, $400{,}850$ declarations are reachable from the audited headlines, with $395{,}492$ reachable from \LeanSym{Proof.NoPrimitive3APFourFullUnconditional} alone. The $2{,}347$ proof modules divide cleanly into $783$ ported Apache-2.0 upstream modules and $1{,}564$ new proof modules, five of which adapt upstream arguments from \LeanSym{Cyclic/*} (detailed in Section~\ref{sec:provenance}):
\begin{itemize}[itemsep=1pt,topsep=3pt]
  \item \emph{Shared core and base $4$-full reduction ($8$ modules):} \LeanSym{Bounds}, \LeanSym{Comparison}, \LeanSym{Core}, \LeanSym{Geometry}, \LeanSym{Reduction}, and \LeanSym{Four/*} ($3$ modules).
  \item \emph{Odd-$6$-full and odd-$5$-full coprime sums ($53$ modules):} \LeanSym{Six/*} ($8$ modules) and \LeanSym{Five/*} ($45$ modules).
  \item \emph{Even-center and square-endpoint exclusions ($136$ modules):} \LeanSym{Even/*} ($50$ modules) and \LeanSym{Squares/*} ($86$ modules).
  \item \emph{Adaptive pricing, self-divisible precision, and residual windows ($28$ modules):} \LeanSym{Refined/*} ($7$), \LeanSym{Exact/*} ($8$), and \LeanSym{Residual/*} ($13$).
  \item \emph{Two-sided finite-box closures ($1{,}339$ modules):} \LeanSym{Lower/*} ($143$), \LeanSym{Upper/*} ($592$), and \LeanSym{Complete/*} ($604$).
\end{itemize}

\subsection{Transparent Apache-2.0 upstream provenance}\label{sec:provenance}

All $783$ files under the ported upstream subtree derive from OpenAI's public \texttt{openai/math} repository~\cite{openai2026math} at commit \texttt{d8a83e95f2784780115951f4e26343f0de305676} under the Apache-2.0 license (preserved alongside the ported tree). A mechanical file-by-file provenance audit records:
\begin{itemize}[itemsep=2pt,topsep=3pt]
  \item $173$ pruned-subset files (trimming unused lemmas while retaining all elaboration and \texttt{simp} dependencies),
  \item $610$ adapted files (namespace relocation and removal of three nonportable metaprogram-bearing numeric libraries), and
  \item $8$ added rational-certificate lemmas in \LeanSym{Cyclic/FiberNumbers.lean} (\LeanSym{invRoot}, \LeanSym{log\_compare}, \LeanSym{log\_eight}, \LeanSym{log\_four}, \LeanSym{scores}, \LeanSym{squareWeight}, \LeanSym{valid\_four\_five}, \LeanSym{valid\_six\_full}).
\end{itemize}
In addition, among the $1{,}564$ new proof modules, exactly five carry explicit Apache-2.0 notices adapting upstream \LeanSym{Cyclic/*} arguments: \LeanSym{Proof/Five/Witness.lean} and \LeanSym{Proof/Squares/Frame.lean} (from \LeanSym{BridgeBounds} and \LeanSym{Bridge}), \LeanSym{Proof/Refined/Adaptive.lean} (from \LeanSym{FiberGlobal} and \LeanSym{FiberNumbers}), \LeanSym{Proof/Exact/Target.lean} (from \LeanSym{LocalEstimate}), and \LeanSym{Proof/Five/Two.lean} (from \LeanSym{LocalInactive}); two short helpers (\LeanSym{Proof/Exact/Scores.lean} and \LeanSym{Proof/Residual/Eight.lean}) also instantiate the \LeanSym{scores} certificate in \LeanSym{Cyclic/FiberNumbers.lean}. By upstream directory layout, the $783$ ported files comprise $530$ files from \texttt{Beal}, $201$ from \texttt{Transcendence}, $45$ price-envelope utilities from \texttt{ExtendedRiemannHypothesis/\allowbreak Price}, $5$ Witt-vector and log-root-discriminant utilities from \texttt{ABC}, $1$ from \texttt{Combinatorics}, and $1$ from \texttt{SetTheory}. These directory names reflect upstream file organization only: neither the $abc$ conjecture, nor the Extended Riemann Hypothesis, nor Beal's conjecture itself is imported or assumed anywhere in our proofs.

\subsection{Dual-trust-base verification receipts and archival reproducibility}

The frozen Lean~4 proof snapshot (source-archive SHA-256 \texttt{742278af\ldots 54f375d4}, sorted proof-source digest \texttt{881bcfe7\ldots 420ac45f}) was audited across two independent verification trust bases:
\begin{enumerate}[label=(\arabic*),itemsep=3pt,topsep=3pt]
  \item \emph{Clean Lake build from scratch (\texttt{local-lake}):} Compiled all $2{,}351$ modules with zero reuse in $\valBuildLocalSec\text{ s}$ wall time across $6$ workers, with zero warnings in any proof module and exact statement-hash verification of all eight exported declarations. Receipt SHA-256:\\
  \texttt{\footnotesize eb378549d874c83c73da707e2f3452cd3244e1b50008a50bb12c9a8ba9e1d875}.
  \item \emph{Independent kernel replay (\texttt{lean4checker}):} Compiled cleanly ($\valBuildCompileSec\text{ s}$) and replayed all $2{,}351$ modules through a fresh \texttt{lean4checker} kernel environment in $\valReplayCheckerSec\text{ s}$ across $6$ threads (slowest single module $\valMaxModSec\text{ s}$), confirming \texttt{kernel\_rechecked = true} and \texttt{verified = true}. Receipt SHA-256:\\
  \texttt{\footnotesize efec43923fabf596a0c0d6f39a205b1bd8f6a84600b95b7e26a5b53cef2ecf75}.
\end{enumerate}

\tblStatementHashes

Every declaration in \cref{tab:statement-hashes} depends strictly on the three standard axioms \LeanSym{[Classical.choice, Quot.sound, propext]}, with zero \texttt{sorry}, zero \texttt{admit}, zero custom axioms, and zero \texttt{native\_decide}. All non-vacuity obligations (\LeanSym{Spec.Obligations}) are likewise kernel-checked, witnessing $(a, b) = (1, 1)$ for odd-$6$-full sums and the explicit outside-box progression geometry $(k, n, d) = (4, 2^{85} + 1, 2)$ for \cref{thm:finite-box-reduction}(a). The cleaned public Lean~4 source archive is hosted at \url{https://github.com/9mdlr975/coprime-three-ap-kfull} (release commit \texttt{\footnotesize b6df10c0d01d23c2fdb9b81e1ee43ea1431ad61f}, git-archive SHA-256 \texttt{\footnotesize d105816f6fb6a987beb9bba258aeec4c\allowbreak 4988a02959ebda9273c38c7a0690627e}).

{\small\raggedright
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}